\documentclass[11pt]{article}
\usepackage[a4paper,left=24mm,right=24mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{needspace}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{
  bookmarksnumbered=true,
  pdfkeywords={Schur products, algebraic geometry codes, linear series, rigidity, vector bundles},
  pdfauthor={Yangcheng Li},
  pdftitle={Sharp rigidity thresholds for Schur square roots of algebraic geometry codes},
  pdfsubject={Rigidity thresholds for Schur square roots on algebraic curves}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}

\newcommand{\cM}{\mathcal M}

\newcommand{\cO}{\mathcal O}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Span}{\operatorname{Span}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\ev}{\operatorname{ev}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\sq}[1]{#1^{\langle2\rangle}}

\begin{document}

\title{Sharp rigidity thresholds for Schur square roots\\of algebraic geometry codes}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Fix a smooth projective geometrically integral curve $X$ of genus $g$
over a finite field $k$, a line bundle $\cM$ of degree $2d$ with $d\ge2g+1$,
and $n>2d$ distinct rational points. Suppose that the Schur square of a
linear code $C$ is monomially equivalent to the complete evaluation code
of $\cM$. For every $g\ge0$ and every lower bound $1\le r\le d+1-g$
on $\dim C$, we determine the least uniform length forcing $C$, up to
monomial equivalence, to come from a subspace of $H^0(X,L)$ at the same
points, with $L^{\otimes2}\simeq\cM$ over $k$. In particular, for $g\ge1$
and $r=d+1-g$, the sharp length is $2d+4$ if $d=2g+1$ and $2d+3$
otherwise. Every such root then comes from a complete linear series.
At the unrestricted threshold, existence of a monomial root is equivalent
to divisibility of $[\cM]$ by two in $\Pic(X)$.
We lift coordinatewise products to a symmetric form on a vector bundle.
Its determinant bounds the number of points at which the form has rank
one. We construct counterexamples one point below each threshold.
In low degree, trigonal and tetragonal curves account for the two
competing terms in the formula.
\end{abstract}



\section{Introduction}\label{sec:intro}
Let $L$ be a line bundle on a smooth curve $X$ of genus $g$.
Evaluating two sections of $L$ at the same points and multiplying
the resulting words coordinatewise gives the evaluation of their
product in $H^0(X,L^{\otimes 2})$. If $\deg L\ge2g+1$, these
products span $H^0(X,L^{\otimes 2})$. With compatible choices
of fiber coordinates, the complete evaluation code of $L$ therefore
has the complete evaluation code of $L^{\otimes 2}$ as its Schur
square \cite{Goppa,RandProducts,CouvreurRand}.

Now fix the curve $X$, the evaluation points, and a target line
bundle $\cM$. Suppose the Schur square of an arbitrary linear code
$C$ is monomially equivalent to the complete evaluation code of
$\cM$. How many points force $C$ to come from a linear series on
this same marked curve, with underlying line bundle $L$ satisfying
$L^{\otimes 2}\simeq\cM$ over the ground field?

On the elliptic curve $y^2=x(x-1)(x-3)$ over $\F_{101}$, a degree-eight
line bundle with no rational square root illustrates the role of a single
mark. Its evaluation at ten specified points is the Schur square of a
four-dimensional code. Adjoining an eleventh point gives a code with no
Schur square root even up to monomial equivalence
(Section~\ref{sec:example}). For fixed genus and target degree, we
determine this rigidity threshold uniformly over all finite fields and
marked curves, both for arbitrary roots and for roots of a prescribed
minimum dimension.

\paragraph{Related inverse problems.}
Randriambololona asked how to recognize a Schur square, how many
roots a code can have, and how to find them \cite[Appendix~C]{RandProducts}.
One line of work infers structure from the dimension of a product
code. Mirandola and Z\'emor characterized critical pairs for the
product Singleton bound \cite{MirandolaZemor}. Couvreur asked
whether an $r$-dimensional code whose square has dimension
$2r-1+\gamma$, with $1\le\gamma\le r-3$, is contained in an
evaluation code on a curve of genus at most $\gamma$. His question
assumes that the square admits no direct-sum decomposition into
two nonzero subcodes with disjoint supports
\cite[Definition~9 and Question~1]{CouvreurQuestion}. In the function-field setting,
bounds on the dimension of a product space constrain the genus of the
generated field and the codimension of the original space in a
Riemann--Roch space \cite{BCZ,CZ}.

Couvreur, Tan{\i}sal{\i} and Z\'emor \cite{CTZ} study MDS codes
with $\dim\sq C=2\dim C$. When the square is also MDS, their
alternatives include elliptic codes and codimension-one subcodes of
Reed--Solomon codes. The same dimension identity occurs here when
$g=1$ and $\dim C=d$. Our hypotheses prescribe the full square and
its marked curve, and impose no MDS condition on either code.
The dimension of the square alone does not supply this input.

Other inverse problems start with a geometric representation.
Pellikaan, Shen and van Wee proved that every linear code admits
an algebraic-geometric representation if the curve and divisor
degree may vary \cite{PSW}. Munuera and Pellikaan studied when two
divisors on a given curve yield equal codes \cite{MP}.
M\'arquez-Corbella, Mart\'inez-Moro and Pellikaan gave conditions
under which a complete evaluation code determines its geometric
representation \cite{MMPRecovery}. Proper subcodes can have the same
square as their geometric ambient codes \cite{MMPGaps,CMPClosure}.
Here the input consists of the entire square code together with its
curve, line bundle and marking. The root may be any linear code.
At and above the rigidity threshold, we recover a linear series on the
given curve whose evaluation at the marked points is monomially
equivalent to the root.

\subsection{The prescribed square}
Let $k=\F_q$. For a linear code $C\le k^n$, its \emph{Schur square} is
\[
 \sq C=\Span_k\{u*v:u,v\in C\},\qquad
 u*v=(u_1v_1,\ldots,u_nv_n).
\]
Two codes are \emph{monomially equivalent}, written
$\sim_{\rm mon}$, if a permutation and nonzero coordinate scalings
carry one onto the other. An \emph{exact root} of $B$ satisfies
$\sq C=B$. A \emph{monomial root} satisfies $\sq C\sim_{\rm mon}B$.
An \emph{alignment} is a choice of scalars $a_i\in k^\times$ and a
permutation $\pi$ with $\diag(a_i)\pi(\sq C)=B$.
The scalars in an alignment can be arbitrary elements of $k^\times$.
A scaling of the root itself by $u_i$ induces the scaling $u_i^2$ on
its square.

Let $X/k$ be a smooth projective geometrically integral curve of genus
$g\ge1$, and fix an ordered tuple of distinct $k$-rational
points $P_1,\ldots,P_n$. Write $D=P_1+\cdots+P_n$ for their
divisor and evaluate in the chosen order. For a line bundle $A$ write
$H^0(A)=H^0(X,A)$ and $h^i(A)=\dim_k H^i(X,A)$.
Trivializations of the fibers at the marks define the evaluation map
$\ev_D$. Fix a line bundle $\cM$ over $k$ with $\deg\cM=2d$ and
trivializations at $D$. We assume
\begin{equation}\label{eq:data-paper}
 d\ge2g+1,\qquad n>2d,\qquad
 B=\ev_D H^0(\cM),\qquad b=2d+1-g,\quad k_0=d+1-g .
\end{equation}
Since $n>\deg\cM$, evaluation on $H^0(\cM)$ is injective and each
word of $B$ lifts to a unique section of $\cM$. Riemann--Roch gives $\dim B=b$ and $h^0(L)=k_0$ for
every line bundle $L$ of degree $d$.

A root $C$ is \emph{geometric for $(X,D,\cM)$} if there are a
line bundle $L$ over $k$, an isomorphism $\phi:L^{\otimes 2}\xrightarrow{\sim}\cM$ over $k$,
and a subspace $W\subseteq H^0(L)$ satisfying
\begin{equation}\label{eq:surjectivity}
 C\sim_{\rm mon}\ev_D W,\qquad
 \Sym^2 W\twoheadrightarrow H^0(\cM),\quad
 s\odot t\longmapsto\phi(st).
\end{equation}
A geometric root is \emph{complete} if $W=H^0(L)$, equivalently
if $\dim C=k_0$. The multiplication theorem for line bundles of
degree at least $2g+1$ gives a complete monomial root for every
$k$-rational square root of $\cM$.

\subsection{Rigidity and sharp lengths}
We first give a length bound valid in every positive genus.
\begin{theorem}[Rigidity]\label{thm:rigidity}
Under \eqref{eq:data-paper}, assume $n\ge3d$, with $n>3d$ when
$(g,d)=(1,3)$. Every monomial root of $B$ is geometric for
$(X,D,\cM)$. In particular, $B$ has a monomial root if and only if
$\cM$ has a square root over $k$.
\end{theorem}

For $1\le r\le k_0$, let $T(g,d;r)$ be the least integer $N>2d$
with the following property. For every finite field and every choice of
data satisfying \eqref{eq:data-paper} with $n\ge N$, every monomial
root of dimension at least $r$ is geometric. Set $T(g,d)=T(g,d;1)$.
Sharpness means that for some choice of these data at length
$T(g,d;r)-1$ there is a nongeometric root of dimension at least $r$.

The simplest sharp threshold occurs at $r=k_0$, the dimension of a
complete series of degree $d$.

\begin{theorem}[Complete-dimension threshold]\label{thm:complete-short}
Under \eqref{eq:data-paper}, for every $g\ge1$ one has
\begin{equation}\label{eq:complete-classification}
 T(g,d;k_0)=
 \begin{cases}
 2d+4,& d=2g+1,\\
 2d+3,& d\ge2g+2 .
 \end{cases}
\end{equation}
At and above this length, every monomial root of dimension at least $k_0$
is monomially equivalent to $\ev_D H^0(X,L)$ for a line bundle $L$
over $k$ with $L^{\otimes2}\simeq\cM$.
\end{theorem}

At the minimum degree $d=2g+1$, one extra point is necessary in every
positive genus. For $g\ge2$, Theorem~\ref{thm:min-scroll} explains this
by exhibiting two nonisomorphic curves with $2d+3$ common marked points.
A complete series on one curve has the prescribed square on the other.

We next give the sharp thresholds for unrestricted roots and for the
other dimension bounds. In genus one write
$e_d=\lceil(2d-1)/3\rceil$ for $d\ge4$.

\begin{theorem}[Unrestricted roots]\label{thm:global-summary}\label{thm:sharp}
For $g=1$, the sharp length is $T(1,3)=10$ and
$T(1,d)=4d-2e_d+1$ for $d\ge4$.
For $g\ge2$ and $2d\ge5g-2$ it is
\[
 T(g,d)=4d-2\lfloor(2d+g)/3\rfloor+1
\]
with three exceptional values
$T(2,5)=14$, $T(2,6)=15$, and $T(3,7)=18$.
For $g\ge2$ and $2d\le5g-3$, put $p=5g-3-2d$. Then
\begin{equation}\label{eq:all-low}
 T(g,d)=4d-4g+5+2\max\!\left\{
 \left\lfloor\frac p4\right\rfloor+\left\lfloor\frac p8\right\rfloor,
 \left\lfloor\frac{4p}{11}\right\rfloor\right\}.
\end{equation}
\end{theorem}

In genus at least two, our examples at length $T(g,d)-1$ are exact roots. In genus one and $d\ge4$, we can take the
target line bundle to have no square root over the ground field
(Section~\ref{sec:boundary-family}). Appendix~\ref{sec:cubic}
gives the length-nine example for $d=3$.

\begin{theorem}[Roots of dimension at least $r$]\label{thm:proper-all}\label{thm:dimension}
Let $1\le r\le k_0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item In genus one, $T(1,3;r)=10$ for $1\le r\le3$. For $d\ge4$,
\[
 T(1,d;r)=4d-2\max\{e_d,r-1\}+1 .
\]
\item Suppose $g\ge2$ and $r<k_0$. Put $p=5g-3-2d$.
If $p<0$ or $r\ge g+2$, then
\begin{equation}\label{eq:proper-linear}
 T(g,d;r)=\min\{T(g,d),\,2d+2(k_0-r)+3\}.
\end{equation}
If $p\ge0$ and $r\le g+1$, put $x=g+1-r$,
$J_3=\lfloor p/4\rfloor+\lfloor p/8\rfloor$ and
$J_4=\lfloor4p/11\rfloor$. Then
\begin{equation}\label{eq:proper-low}
 T(g,d;r)=4d-4g+5+2\max\!\left\{
 \min\{J_3,\lfloor3x/2\rfloor\},\,
 \min\{J_4,\lfloor4x/3\rfloor\}\right\}.
\end{equation}
\end{enumerate}
\end{theorem}

For $(g,d)=(7,16)$ the thresholds are $41$ for $1\le r\le8$,
$37$ for $r=9$, and $35$ for $r=k_0=10$. Thus at length $35$ every
root of dimension at least ten comes from a complete series, whereas
Proposition~\ref{prop:hg-boundary} gives a ten-dimensional nongeometric root
at length $34$. Section~\ref{sec:genus-zero} treats the rational curve.

\begin{table}[htbp]
\centering\small
\caption{Sharp lengths at a glance. Here $k_0=d+1-g$, $p=5g-3-2d$ and $a=\lfloor(2d+g)/3\rfloor$.
For $d\ge4$ put $e_d=\lceil(2d-1)/3\rceil$.}
\label{tab:guide}
\begin{tabular}{@{}lll@{}}
\toprule
Genus and degree & Dimension bound & $T(g,d;r)$\\
\midrule
$g=0$ & all $r$ & $4d-2\max\{a,r-2\}+1$\\
$g=1$, $d=3$ & all $r$ & $10$\\
$g=1$, $d\ge4$ & all $r$ & $4d-2\max\{e_d,r-1\}+1$\\
$g\ge2$, $d=2g+1$ & $r=k_0$ & $2d+4$\\
$g\ge2$, $d\ge2g+2$ & $r=k_0$ & $2d+3$\\
$g\ge2$, and either $p<0$ or $r\ge g+2$ & $r<k_0$ & \eqref{eq:proper-linear}\\
$g\ge2$, $p\ge0$ & $r\le g+1$ & \eqref{eq:proper-low}\\
\bottomrule
\end{tabular}
\end{table}

\needspace{16\baselineskip}
\begin{corollary}[Arithmetic criterion]\label{cor:pic}
Let $n\ge T(g,d;r)$ and let $L_0=\cO_X(dP_1)$. A monomial root of
dimension at least $r$ exists if and only if
\[
 [\cM\otimes L_0^{-2}]\in 2\operatorname{Jac}(X)(k).
\]
When the condition holds, the isomorphism classes of square-root line
bundles form a torsor under $\operatorname{Jac}(X)(k)[2]$.
In particular, if the Jacobian has odd order over $k$, there is a unique
such class. At $r=k_0$ this gives a unique monomial equivalence class of
roots of dimension at least $k_0$ in the odd-order case.
\end{corollary}
\begin{proof}
The threshold forces any such root to come from a square-root line
bundle. Conversely, any square-root line bundle gives a complete root
of dimension $k_0$ by Lemma~\ref{lem:normalgen}. The rational point $P_1$
identifies degree-zero line bundle classes over $k$ with
$\operatorname{Jac}(X)(k)$. Writing $L=L_0\otimes A$ reduces the
equation to $A^2\simeq\cM\otimes L_0^{-2}$. Each nonempty fiber of
doubling is a coset of its kernel. For $r=k_0$ the series is complete,
and different fiber coordinates give diagonally equivalent codes.
\end{proof}

For smaller $r$, one line bundle can support several generating
subspaces. The criterion concerns monomial roots. For a fixed choice
of target coordinates an alignment need not have square multipliers.
In characteristic two, however, the criterion also decides existence of
an exact root of dimension at least $r$. Indeed, if
$\diag(a_i)\pi(\sq C)=B$, choose $u_i\in k^\times$ with $u_i^2=a_i$,
which is possible because $k$ is finite. Then $\diag(u_i)\pi(C)$
has square exactly $B$.

\paragraph{Proof strategy.}
After alignment, the products of basis words of $C$ lift uniquely to
sections of $\cM$. They form a symmetric matrix of rank one at
every marked point. Each $2\times2$ minor is a section of
$\cM^{\otimes2}$ of degree $4d$ and vanishes at every mark, so $n>4d$
already forces generic rank one. To obtain the sharp thresholds, we
pass to the quotient by the kernel of the matrix. This gives a
vector bundle $F$ of rank $t$ carrying a generically nondegenerate
$\cM$-valued symmetric form. Rank one for some alignment is equivalent to geometricity
(Corollary~\ref{cor:alignment-rank}). In that case the form identifies
$F^{\otimes 2}$ with $\cM$ over $k$, and its generating sections recover $C$. If $t\ge2$, its determinant vanishes to order at least
$t-1$ at each mark. This gives
\[
 (t-1)n\le 2dt-2\deg F .
\]
The products must also span $H^0(\cM)$, so a bound on
$h^0(\Sym^2 F)$ gives a second restriction on $\deg F$.
Together the two inequalities exclude higher rank once $n$ is large
enough (Sections~\ref{sec:bundle} and~\ref{sec:bounds}).

In genus one and degree $d\ge4$, we attain the last exceptional length by
adjoining a function whose square agrees at the marks with a section
of $\cM$ (Section~\ref{sec:boundary-family}). In higher genus, prescribing
the poles of an extra section gives the sharp examples in large
degree (Section~\ref{sec:hg-boundary}).
When $2d\le5g-3$, the residual series of the determinant of a
rank-two lift restricts the possible lengths. Trigonal and tetragonal
constructions give the two terms in \eqref{eq:all-low}
(Section~\ref{sec:low-uniform}). Section~\ref{sec:dimension-all}
tracks the dimensions of these constructions and proves the bound
at the complete dimension $k_0$.

\section{Lifting products to a vector bundle}\label{sec:bundle}

Fix an alignment of the Schur square with $B$. After applying its
permutation to $C$, we may write
$\diag(a_1,\ldots,a_n)\sq C=B$, where $a_i\in k^\times$.
We retain the notation $C$ for this reordered code. Choose a basis
$c_1,\ldots,c_{r_C}$ of $C$. Since evaluation on $H^0(\cM)$ is
injective, each aligned product
$\diag(a_1,\ldots,a_n)(c_i*c_j)$ has a unique lift
$s_{ij}\in H^0(\cM)$. The symmetric matrix $S=(s_{ij})$ has rank
one at every marked point. We bound its generic rank, that is, its
rank over $k(X)$ after trivializing $\cM$.

We write $\deg F=\deg(\det F)$ for a vector bundle $F$.

\begin{lemma}[The lifted form]\label{lem:bundle}
For the chosen alignment, put $r_C=\dim C$. There are a vector
bundle $F$ on $X$, a generating subspace
$W\subseteq H^0(X,F)$ of dimension $r_C$, and a symmetric form
$\beta:F\otimes F\to\cM$ that is generically nondegenerate.
The products $\beta(w,w')$, for $w,w'\in W$, span $H^0(\cM)$,
and $\beta$ has rank one at every $P_i$. Writing $t=\rk F$ and
$e=\deg F$, one has
\begin{equation}\label{eq:det-bound}
  1\le t\le r_C,\qquad e\ge0,\qquad (t-1)n\le2dt-2e.
\end{equation}
If $e=0$, then $F\simeq\cO_X^t$, $r_C=t$, and
$b\le\binom{t+1}{2}$. If $t=1$, then $F^{\otimes2}\simeq\cM$
over $k$, and the evaluation of $W$ is diagonally equivalent to $C$.
\end{lemma}

\begin{proof}
\emph{Construction of the form.}
The evaluations of the $s_{ij}$ span $B$. By injectivity of
$\ev_D$, the sections themselves span $H^0(\cM)$.
Let $v_\ell=(c_1(\ell),\ldots,c_{r_C}(\ell))^{\mathsf T}$ be
the $\ell$th generator column. Then
\[
 S(P_\ell)=a_\ell v_\ell v_\ell^{\mathsf T}.
\]
For every geometric point $P$, we have $H^1(\cM(-P))=0$, so
$\cM$ is globally generated. In particular $B$ has no zero
coordinate, and $v_\ell\ne0$ at every mark.

Put $V=\cO_X^{r_C}$. The matrix $S$ defines a symmetric map
$V\to V^*\otimes\cM$. Its image is torsion-free and hence locally
free on the smooth curve $X$: a finitely generated torsion-free
module over a discrete valuation ring is free. Therefore
$F=V/\ker S\simeq\im S$ is a vector bundle. By symmetry,
$\ker S$ pairs to zero in both arguments, so the form descends to
$\beta:F\otimes F\to\cM$. Over $k(X)$ this is the quotient by
the radical of $S$, and is nondegenerate. In particular, $t$ is
the generic rank of $S$.

Let $w_j$ be the image of the $j$th standard section of $V$.
These sections generate $F$. A constant relation
$\sum_j u_jw_j=0$ would give $Su=0$. Evaluating at $P_\ell$
then gives $v_\ell^{\mathsf T}u=0$ for every $\ell$, contrary
to the linear independence of the basis words unless $u=0$.
Consequently $W=\Span_k\{w_j\}$ has dimension $r_C$.
Since $\beta(w_i,w_j)=s_{ij}$, the composite
\[
 \Sym^2W\longrightarrow H^0(X,\Sym^2F)
          \xrightarrow{\ \beta\ }H^0(\cM)
\]
is surjective. In particular, $b\le h^0(\Sym^2F)$.

\emph{The determinant estimate.}
The surjection on fibers pulls $\beta(P_\ell)$ back to the
rank-one matrix $S(P_\ell)$, so $\beta(P_\ell)$ also has rank one.
Local row operations therefore make $t-1$ rows divisible by a
uniformizer at $P_\ell$.

Taking determinants of $F\to F^*\otimes\cM$ gives a nonzero
section
\[
 \det\beta\in
 H^0\!\left(X,\cM^{\otimes t}\otimes(\det F)^{-2}\right).
\]
Its zero divisor contains $(t-1)D$, whereas its degree is
$2dt-2e$. This proves the last inequality in
\eqref{eq:det-bound}. A wedge of $t$ generically independent
generators gives a nonzero section of $\det F$, so $e\ge0$.
If $e=0$, this section has no zeros and the generators give an
isomorphism $\cO_X^t\simeq F$. Hence
$t\le r_C\le h^0(F)=t$, and the spanning products give
$b\le\dim\Sym^2W=\binom{t+1}{2}$.

\emph{Recovery in rank one.}
If $t=1$, the form is a map of line bundles
$\beta:F^{\otimes2}\to\cM$. A zero of this map would be a common
zero of all the $s_{ij}$. They span $H^0(\cM)$, and $\cM$ is
globally generated, so $\beta$ is an isomorphism over $k$.
Trivialize $F$ at $P_\ell$ and let $u_\ell$ be the column of
values of the $w_j$. The nonzero matrix $S(P_\ell)$ is a scalar
multiple of both $u_\ell u_\ell^{\mathsf T}$ and
$v_\ell v_\ell^{\mathsf T}$. Comparing column spaces gives
$ku_\ell=kv_\ell$. Thus the two columns differ by a scalar in
$k^\times$ at each mark, which identifies $\ev_D W$ with the reordered code. The product map is surjective by
construction.
\end{proof}

\begin{corollary}[A rank-one criterion for geometricity]\label{cor:alignment-rank}
A monomial root $C$ of $B$ is geometric for $(X,D,\cM)$ if and only
if some alignment of its square with $B$ has a lifted matrix of generic
rank one. For such an alignment the recovered series is complete
exactly when $\dim C=k_0$.
\end{corollary}
\begin{proof}
The generic rank for a fixed alignment is independent of the basis of
the root. A basis change by $U$ replaces $S$ by $USU^{\mathsf T}$,
by uniqueness of the lifted products. If $S$ has rank one,
Lemma~\ref{lem:bundle} recovers $F^{\otimes2}\simeq\cM$ and the
generating subspace over $k$. Since $\deg F=d$, Riemann--Roch gives
$h^0(F)=k_0$.

Conversely, take $L,\phi,W$ as in \eqref{eq:surjectivity} and fix
fiber coordinates on $L$. After reordering $C$, its generator rows
may be written as the evaluations of a basis $s_j$ of $W$ multiplied
at the $i$th mark by $u_i\in k^\times$. Let $\rho_i$ represent
$\phi$ in the chosen fiber coordinates at $P_i$. Multiplying the
square by $a_i=\rho_i/u_i^2$ in coordinate $i$ aligns it with $B$.
By injectivity of evaluation the lifted entries are $\phi(s_js_h)$.
Trivialize $L$ at the generic point and let $v$ be the column of the
basis sections in this trivialization. The lifted matrix is a nonzero
scalar multiple of $vv^{\mathsf T}$ and has rank one.
\end{proof}

\begin{lemma}[Multiplication of sections in degree at least $2g+1$]\label{lem:normalgen}
If $L$ has degree $d\ge2g+1$, then
$\Sym^2H^0(L)\to H^0(L^2)$ is surjective.
\end{lemma}
\begin{proof}
Over $\bar k$, every line bundle of degree at least $2g+1$ is
normally generated \cite{Mumford}. The multiplication map over
$\bar k$ is the scalar extension of the one over $k$, so surjectivity
descends to $k$.
\end{proof}

We next bound sections of $F$ and $\Sym^2F$ using only its
determinant. We shall apply Clifford's inequality
$h^0(A)\le1+\deg(A)/2$ when $h^0(A),h^1(A)>0$
\cite[Chap.~IV]{Hartshorne}.

\begin{lemma}[Sections of a generated bundle]\label{lem:sections}
Let $F$ be a globally generated bundle of rank $t\ge2$, and set
$L=\det F$. Then
\begin{align}
 h^0(F)&\le t-1+h^0(L),\label{eq:h0F}\\
 h^0(\Sym^2F)&\le
 \binom{t}{2}+(t-1)h^0(L)+h^0(L^{\otimes2}).\label{eq:sym-bound}
\end{align}
If $g\ge1$ and $e=\deg L>0$, the latter bound is at most
$\binom{t}{2}+(t+1)e$.
\end{lemma}

\begin{proof}
We may extend scalars to an algebraic closure. A general choice of
$t-1$ global sections is independent at every point. Indeed, at a
fixed point the evaluation map is surjective, and the dependent
$(t-1)$-tuples in a $t$-dimensional fiber have codimension two.
Allowing the point to vary in a curve still leaves a proper locus
of bad tuples. Thus the chosen sections give an exact sequence
\[
 0\longrightarrow\cO_X^{t-1}\longrightarrow F
       \longrightarrow L\longrightarrow0.
\]
Taking sections gives \eqref{eq:h0F}. For $U=\cO_X^{t-1}$, the
filtration $\Sym^2U\subset U\cdot F\subset\Sym^2F$ has
successive quotients
\[
 \cO_X^{\binom t2},\qquad L^{\oplus(t-1)},\qquad L^{\otimes2}.
\]
This follows from a local splitting $F\simeq U\oplus L$ and is
valid in every characteristic. Taking sections of the successive
extensions proves \eqref{eq:sym-bound}.

A line bundle $A$ of positive degree $a$ on a positive-genus curve
has $h^0(A)\le a$. This follows from Riemann--Roch if $h^1(A)=0$;
otherwise, when $h^0(A)>0$, Clifford gives
$h^0(A)\le\lfloor a/2\rfloor+1\le a$.
Applying this to $L$ and $L^{\otimes2}$ proves the last assertion.
\end{proof}

\section{Length bounds for geometric roots}\label{sec:bounds}

Fix an alignment and use the notation of Lemma~\ref{lem:bundle}:
$t=\rk F$, $e=\deg F$ and $L=\det F$. Rank one recovers the
root. For $t\ge2$, the determinant estimate and the spanning
products give
\[
 n\le2d+\frac{2(d-e)}{t-1},\qquad
 b=2d+1-g\le h^0(\Sym^2F).
\]
At a fixed length, the first inequality bounds $e$ from above,
whereas the section estimates of Lemma~\ref{lem:sections} bound
it from below. A minimum root dimension supplies the additional
constraint $r_C\le h^0(F)$.

\subsection{All roots in positive genus and the elliptic threshold}

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
Suppose $t\ge2$. If $t\ge4$, \eqref{eq:det-bound} and $e\ge0$
give $n\le2dt/(t-1)\le8d/3<3d$. If $t=3$, the same estimate
gives $0\le e\le3d-n$. Thus $n=3d$, $e=0$ and $b\le6$.
Since $d\ge2g+1$ implies $b\ge3g+3$, the only possibility is
$(g,d)=(1,3)$, which the strict length hypothesis excludes.

If $t=2$, the determinant bound gives $e\le d/2$. Degree zero
would give $b\le3$, again impossible. For $e>0$,
Lemmas~\ref{lem:bundle} and~\ref{lem:sections} give
\[
 2d+1-g=b\le1+3e\le1+3d/2,
\]
forcing $d\le2g$. This contradicts the standing assumption.
Every alignment therefore has rank one and recovers the root.
The converse existence assertion follows from
Lemma~\ref{lem:normalgen}.
\end{proof}

\begin{proof}[Proof of the elliptic upper bound]
We prove the genus-one assertion of Theorem~\ref{thm:sharp}
for $d\ge4$. On an elliptic curve a positive-degree line bundle
of degree $e$ has exactly $e$ sections by Riemann--Roch.
For $t=2$, degree zero would give $2d=b\le3$. If $e>0$, the
spanning products and \eqref{eq:sym-bound} give
\[
 2d=b\le1+h^0(L)+h^0(L^2)=1+3e.
\]
Hence $e\ge e_d=\lceil(2d-1)/3\rceil$, and the determinant
bound yields $n\le4d-2e_d$. Put $N_d=4d-2e_d+1$.

At $n\ge N_d$, the inequality $e_d\le(2d+1)/3$ gives
$n\ge(8d+1)/3>8d/3$, excluding $t\ge4$ by
\eqref{eq:det-bound}. For $t=3$ it gives
$e\le3d-n\le(d-1)/3$. Degree zero would imply $2d\le6$.
For positive degree, \eqref{eq:sym-bound} gives the contradiction
\[
 2d\le3+4e\le(4d+5)/3<2d.
\]
The lift therefore has rank one. The case $d=3$ follows from
Theorem~\ref{thm:rigidity}, and Section~\ref{sec:boundary-family}
constructs the boundary examples for $d\ge4$.
\end{proof}

\subsection{Roots of prescribed minimum dimension}

\begin{proof}[Proof of the elliptic dimension bound]
For the $d\ge4$ case of Theorem~\ref{thm:dimension}\textup{(i)}, first take
$e_d+1\le r\le d$, put $r_C=\dim C\ge r$, and assume
$n\ge4d-2r+3\ge2d+3$. Suppose $t\ge2$.
If $e>0$, the elliptic identity $h^0(L)=e$ and
\eqref{eq:h0F} give $e\ge r_C-t+1$. Substitution into
\eqref{eq:det-bound} yields
\begin{equation}\label{eq:dimension-rank}
 n\le2d+2+\frac{2(d-r_C)}{t-1}.
\end{equation}
For $r_C>d$ the right side is less than $2d+2$.
For $r_C\le d$, it is at most
$4d-2r_C+2\le4d-2r+2$. Both contradict the assumed length.

If $e=0$, Lemma~\ref{lem:bundle} gives $r_C=t$, so
$n\le2d+2d/(t-1)\le2d+2d/(r-1)$. Set $h=d-r\ge0$.
Since $r\ge e_d+1\ge4$,
\[
 \frac{2d}{r-1}
 =2+\frac{2(h+1)}{r-1}
 \le2+\frac{2(h+1)}3<3+2h.
\]
Thus $n<2d+3+2h=4d-2r+3$, again a contradiction.
Section~\ref{sec:boundary-family} attains this bound one
coordinate below it in each stated dimension.

For $1\le r\le e_d$, the unrestricted elliptic bound applies,
and the same construction with dimension $e_d+1$ proves
sharpness. At $d=3$, Theorem~\ref{thm:rigidity} and the
three-dimensional example in Appendix~\ref{sec:cubic} give
$T(1,3;r)=10$ for $1\le r\le3$.
\end{proof}

\begin{proof}[Proof of the complete-dimension upper bounds]
Consider Theorem~\ref{thm:complete-short}.
Assume $g\ge1$ and $r_C\ge k_0=d+1-g$, and suppose $t\ge2$.
At $n\ge2d+4$, the determinant bound gives
\[
 e\le d-2(t-1).
\]
If $e\ge2g-1$, Riemann--Roch and \eqref{eq:h0F} give
$r_C\le t+e-g\le d-t+2-g<k_0$.
If $0<e\le2g-2$, Clifford's inequality, or Riemann--Roch when
$L$ is nonspecial, gives $h^0(L)\le e/2+1$. Consequently
$r_C\le t+e/2\le d/2+1<k_0$, since $d>2g$.
For $e=0$, the identities $r_C=t$ and $0\le d-2(t-1)$ give
the same contradiction. This proves the universal bound $2d+4$.

At $n\ge2d+3$, the determinant bound instead gives
$e\le d-\tfrac32(t-1)$. If $e\ge2g-1$, then
$r_C\le t+e-g\le k_0-(t-1)/2<k_0$.
For $0<e\le2g-2$ the previous Clifford estimate gives
\[
 r_C\le t+e/2
 \le d/2+t/4+3/4
 \le d/2+r_C/4+3/4,
\]
so $r_C\le1+2d/3$. When $e=0$, this follows directly from
$r_C=t$ and the determinant bound. If $d\ge3g+1$, then
$1+2d/3<k_0$, again a contradiction. Thus rank one is forced in
both asserted ranges, and $r_C\ge k_0$ implies $W=H^0(F)$.
The remaining degrees and sharpness are treated in
Section~\ref{sec:complete-dim-end}.
\end{proof}

\subsection{A computable sufficient length in higher genus}\label{sec:clifford}

For $g\ge2$, Clifford's inequality and Riemann--Roch bound the
number of sections of a degree-$a$ line bundle by
\[
 h_g(a)=
 \begin{cases}
  \lfloor a/2\rfloor+1,&0\le a\le2g-2,\\
  a+1-g,&a\ge2g-1 .
 \end{cases}
\]
In degree zero only the trivial bundle has a section. A generated
line bundle cannot have degree one, since its only section up to
scalar would have a zero.

\begin{proposition}[A numerical test for all roots]\label{thm:clifford-envelope}
Let $\mathscr A_{g,d}$ consist of the integer pairs $2\le t\le b$,
$0\le e<d$, $e\ne1$, satisfying
\[
 b\le\binom t2+(t-1)h_g(e)+h_g(2e),\qquad
 b\le\binom{t+h_g(e)}2 .
\]
Every root is geometric if
\begin{equation}\label{eq:clifford-envelope}
 n\ge T_{\rm Cl}(g,d):=
 1+\max\left(\{2d\}\cup
 \left\{\left\lfloor\frac{2dt-2e}{t-1}\right\rfloor:
 (t,e)\in\mathscr A_{g,d}\right\}\right).
\end{equation}
\end{proposition}
\begin{proof}
Over $\bar k$, a general word of $C$ is nonzero at all marks because
$C$ has full support. Multiplication by that word injects $C$ into its
square, so $t\le r_C\le b$. For $t\ge2$, the determinant inequality
and $n>2d$ give $e<d$, and generation of $\det F$ excludes $e=1$.
The two section constraints follow from \eqref{eq:sym-bound} and from
$b\le\binom{r_C+1}{2}$ with $r_C\le t-1+h_g(e)$.
Thus \eqref{eq:det-bound} bounds $n$ by $T_{\rm Cl}(g,d)-1$.
\end{proof}

For later use, suppose that the degree in each rank $t\ge4$ is bounded
by $E_t=E_4-(t-4)c$, where $E_4\le g-1$ and $c>1$. Since
$h_g(e)\le1+e/2$ and $h_g(2e)\le1+e$ for $0\le e\le g-1$,
the first section constraint gives
\begin{equation}\label{eq:rank-monotonicity}
 b\le\Phi(t):=\tfrac12(t+1)(t+E_t),\qquad
 2\bigl(\Phi(t+1)-\Phi(t)\bigr)=2(t+1)+E_t-(t+2)c .
\end{equation}
The difference decreases with $t$. Thus $10+E_4-6c\le0$ and
$b>\Phi(4)$ together exclude every $t\ge4$.

For example, at $(g,d)=(2,5)$ the test gives $T_{\rm Cl}=14$.
The two section constraints force $e\ge4$ at $t=2$ and $e\ge2$ at
$t=3$, so the respective length bounds are $12$ and $13$. At $t\ge4$
the determinant gives $n\le\lfloor10t/(t-1)\rfloor$, at most $13$
for $t=4$ and $12$ thereafter. The pair $(3,2)$ attains $13$ in the
test, and the only possible lift types at this length for a
nongeometric root are $(3,2)$ and $(4,0)$.
Proposition~\ref{prop:hg-small} gives the actual threshold.

\begin{corollary}[A closed higher-genus bound]\label{thm:highgenus-closed}
Let $g\ge2$ and
$d\ge\max\{2g+1,\lceil(5g-2)/2\rceil\}$, with
$(g,d)\ne(2,5)$. Put $a=\lfloor(2d+g)/3\rfloor$.
Every root is geometric when $n\ge4d-2a+1$.
\end{corollary}
Appendix~\ref{sec:closed-proof} proves the bound by evaluating
the rank and section constraints. Sections~\ref{sec:hg-boundary}
and~\ref{sec:next-degrees} give sharpness examples and treat
the exceptional parameters.

\section{A family attaining the elliptic thresholds}\label{sec:boundary-family}

Fix $d\ge4$ and $e_d=\lceil(2d-1)/3\rceil\le e\le d-1$. We construct an
exact nongeometric root of dimension $r=e+1$ at length $N=4d-2e$.
The target has no square root over the ground field.

\subsection{An elliptic curve and a length-ten example}\label{sec:example}
Over $k=\F_{101^s}$ with $s$ odd, let
\begin{equation}\label{eq:fixedE}
 E:\quad y^2=x(x-1)(x-3),\qquad O=\text{point at infinity},\quad T=(0,0).
\end{equation}
A square root of
\begin{equation}\label{eq:no-square-M}
 \cM=\cO_E((2d-1)O+T)
\end{equation}
would, after tensoring with $\cO_E(-dO)$, give a rational half of $T$
under $\Pic^0(E)(k)\simeq E(k)$. For $2Q=T$, the duplication formula gives
$x(2Q)=(x(Q)^2-3)^2/(4y(Q)^2)=0$. But $3^{50}=-1$ in
$\F_{101}$ and $3$ remains a nonsquare in $k$.

For $d=4$, $e=3$ and $k=\F_{101}$ take the five points
$(13,34),(17,24),(20,20),(22,30),(8,49)$ and their negatives,
ordered in opposite pairs. Let $P(x)$ be the monic polynomial with
these five abscissas as roots, and set
\[
 b_0=x^2+14y/x,\qquad a_0=72+70x+28x^2+80x^3+28xy .
\]
The curve equation gives $b_0^2-a_0=P(x)/x$, so $b_0^2$ and $a_0$
agree at the ten marks. The products of
$1,x,y,b_0$ thus evaluate in $\ev_D H^0(\cO_E(7O+T))$ because $b_0$ has poles
of orders four at $O$ and one at $T$, and $a_0\in H^0(\cO_E(7O+T))$.
For the eight product rows $1,x,y,x^2,xy,y^2,b_0,yb_0$, the first
eight columns have determinant $55$ modulo $101$. Hence the products
span the eight-dimensional target, and the root has dimension four.
Adding $(10,23)$ gives length $11=T(1,4)$, where the absence of a
rational square root of $\cM$ excludes every monomial code root.

\subsection{Choosing the evaluation divisor}
Put $K=2d-e$, so $N=2K$. We choose $K$ distinct abscissas $a_i$,
each supporting two distinct rational points, such that
\begin{equation}\label{eq:Pconstant}
 P(x)=\prod_{i=1}^K(x-a_i),\qquad P(0)=3\tau^2,\quad \tau\in k^\times .
\end{equation}
Among abscissas supporting two rational points, the numbers of
squares and nonsquares are both $(\#E(k)-4)/4$.
Indeed, their sum is $(\#E(k)-4)/2$. For the quadratic character $\chi$,
their difference is half the sum of $\chi(a)+\chi((a-1)(a-3))$
over $a\ne0,1,3$. Both terms sum to zero since $\chi(3)=-1$ and
$\sum_{a\in k}\chi((a-1)(a-3))=-1$. The last identity follows by
counting $(a-2-v)(a-2+v)=1$.
Hasse's bound \cite{Silverman} makes each class arbitrarily large as
$s$ ranges over odd integers. Choose $K-1$ square abscissas and one
nonsquare, leaving one further admissible abscissa unused.
As $-1$ is a square, this gives \eqref{eq:Pconstant}. Let $D$ consist
of the two points over each $a_i$.

\subsection{Lifting one extra square}
Write $V=H^0(\cO_E(eO))$, $A=H^0(\cM)$ and $s_0=K-1$.
Since $\operatorname{div}(x)=2T-2O$, one has
$\operatorname{div}(P/x)=D-2s_0 O-2T$. We seek
\begin{equation}\label{eq:boundary-identity}
 b_0\in H^0(\cO_E(s_0O+T)),\qquad a_0\in A,\qquad b_0^2-a_0=P/x .
\end{equation}
If $e$ is odd, take a monic $p$ of degree $(K-1)/2$ with
$\deg(xp^2-P)\le d$, and put
\[
 b_0=p+\tau y/x,\qquad
 a_0=\frac{xp^2-P+\tau^2(x-1)(x-3)}{x}+2\tau p\,y/x .
\]
If $e$ is even, take a monic $R$ of degree $(K-2)/2$ with $R(0)=\tau$
and $\deg((x-1)(x-3)R^2-P)\le d$, and put
\[
 b_0=yR/x,\qquad a_0=\frac{(x-1)(x-3)R^2-P}{x}.
\]
In both cases, matching the $K-d-1=d-e-1$ coefficients below the
leading term of $P$ determines successive coefficients of the monic
polynomial, since each new coefficient enters with multiplier $2$.
The remaining number of free coefficients is $(e+1)/2$ in the odd
case and $e/2$ in the even case, so the latter allows $R(0)=\tau$.
In each formula for $a_0$, the numerator involving $P$ vanishes at zero
by \eqref{eq:Pconstant}, so division by $x$ gives a polynomial of degree
at most $d-1$. The function $y/x$ has a simple pole at
both $T$ and $O$, so $b_0$ has pole orders $1,s_0$ there, while
$a_0\in A$. The curve equation yields \eqref{eq:boundary-identity}, and $b_0V\subset A$ since $s_0+e=2d-1$.

\begin{lemma}\label{lem:triangular}
One has $A=\Span\{vv':v,v'\in V\}+b_0V+k a_0$.
\end{lemma}
\begin{proof}
Since $e\ge3$, products from $V$ span $H^0(\cO_E(2eO))$ by
Lemma~\ref{lem:normalgen}. The monomials $1,x^i$ $(i\ge1)$ and
$x^iy$ $(i\ge0)$ give one function for each pole order
$0,2,3,\ldots$ at $O$. Those of orders at most $2d-1$, together
with $y/x$, form a basis of $A$ by Riemann--Roch.

Put $\delta=3e-2d\ge-1$. Then $s_0=2e-\delta-1\le2e$, and
$b_0-\tau y/x$ is regular at $T$, so the asserted span contains $y/x$.
For $2e+1\le j\le 2d-1$, the desired pole order $j$ is obtained by
multiplying $b_0$ by the basis monomial of order $j-s_0\le e$
whenever $j-s_0\ge2$, since this monomial vanishes at $T$. For
$\delta\ge0$ this gives every missing order.

If $\delta=-1$, then $e$ is odd and $s_0=2e$. Only $j=2e+1$ remains.
Write $a_0=h+2\tau p\,y/x$ with $\deg h\le d-1$ and $\deg p=e$.
Divide $h=\ell p+h_1$ with $\deg h_1<e$ and
$\deg\ell\le d-1-e=(e-1)/2$, so $\ell\in V$. Then
$a_0-\ell b_0=h_1+\tau(2p-\ell)y/x$ has pole order $2e+1$ at $O$.
Subtract a constant multiple of $b_0$ to cancel any pole at $T$.
The resulting sections have all required distinct pole orders.
\end{proof}

Take $C=\ev_D(V+k b_0)$. Since $N>2d$, evaluation is injective
on $A\supset V+k b_0$, and the pole at $T$ gives $\dim C=e+1$.
Equation~\eqref{eq:boundary-identity} and Lemma~\ref{lem:triangular}
give $\sq C=\ev_D A$. Since $\cM$ has no rational square root, $C$ is nongeometric. The lifted form on
$\cO_E\oplus\cO_E(eO)$ has matrix
$\left(\begin{smallmatrix}a_0&b_0\\ b_0&1\end{smallmatrix}\right)$. Its determinant $-P/x$ as a section of $\cM^2(-2eO)$ vanishes exactly on $D$.

Taking $e=\max\{e_d,r-1\}$ gives the boundary root for every minimum
dimension $1\le r\le d$. In particular, for $e_d+1\le r\le d$ this
root has dimension $r$ and length $4d-2r+2$. Adding a point over the
unused abscissa raises the length to $T(1,d;r)$ and excludes every
root of dimension at least $r$ by Theorem~\ref{thm:dimension}.
For $r=e_d+1$ the enlarged target has no root of any dimension.

\section{Sharp thresholds in higher genus}\label{sec:hg-boundary}

A nonzero word with more than $d$ zero coordinates certifies that a
root is nongeometric. Indeed, a nonzero section of a degree-$d$
line bundle has at most $d$ distinct zeros, and monomial equivalence
preserves the number of zeros. We construct such a word by adjoining
one meromorphic section to a very ample series.

\begin{lemma}[Adjoining one section]\label{lem:small-boundary-criterion}
Let $X$ be a smooth projective integral curve of genus $g\ge0$ over
$K=\mathbb C$ or $K=\overline{\mathbb F}_q$. Suppose $d\ge2g+1$
and $L$ is very ample of degree $g\le e\le d-1$, with
$\Sym^2H^0(L)\twoheadrightarrow H^0(L^2)$. If
\[
                 m=2(d-e)\le\min\{h^0(L)+1,d-g\},
\]
then on $X$ there are a degree-$2d$ target $\cM$ and $4d-2e$
distinct marks with an exact nongeometric root of dimension $h^0(L)+1$.
For $K=\overline{\mathbb F}_q$ the data are defined over a finite
extension of $\mathbb F_q$. For $K=\mathbb C$ they specialize to
data with the same properties over some finite field.
\end{lemma}
\begin{proof}
Choose a reduced divisor $V$ of degree $d-e-1$, allowing $V=0$,
and $m$ general distinct points forming a divisor $Z$ disjoint from $V$.
Since $\deg L(V)=d-1\ge2g$, this bundle is globally generated and
$h^0(L(V))=d-g$. General points impose independent conditions on a
space of sections until its kernel vanishes, since each next point
can avoid the zeros of a nonzero section in that kernel. Therefore
restriction to $Z$ has cokernel of dimension at most one on $H^0(L)$
and is surjective on $H^0(L(V))$.

A general section of $L(Z-V)$, of degree $d+1\ge2g+2$, gives a
meromorphic section $z$ of $L$ with simple poles at $Z$ and simple
zeros along $V+T$. Here $T$ is reduced of degree $d+1$ and avoids
$Z+V$, since $L(Z-V)$ separates first-order jets and is generated
at those finitely many points. Set $\cM=L^2(Z)$. Its sections
modulo $H^0(L^2)$ are the principal parts at $Z$, since
$H^1(L^2)=0$. For $w\in H^0(L(V))$, the section $zw$ is regular
at $V$, and its principal parts at $Z$ are the values of $w$ there
scaled by the nonzero polar coefficients of $z$. By the two
restriction ranks, a general $s\in H^0(L(V))$ satisfies
\[
                H^0(\cM)=H^0(L^2)+zH^0(L)+K\,zs.
\]

Take $D$ to be the zero divisor of $z(z-s)$ as a section of $L^2(2Z)$.
The double poles of $z^2$ keep $D$ off $Z$. Require $s$ to have a
simple pole at each point of $V$ and to be nonzero at every point of
$T$. Global generation of $L(V)$ makes these simultaneous open
conditions nonempty. Then $D$ avoids $V$ and contains $T$ with
multiplicity one. Away from $Z+V+T$, a multiple zero requires
$s$ to agree with $z$ to first order. The subspace $H^0(L)$
separates first-order jets there, so the two conditions at a variable
point have incidence dimension at most $h^0(L(V))-1$. Thus general
$s$ also makes $D$ reduced. Its degree is $4d-2e$.

Evaluate $H^0(L)+Kz\subset H^0(L(Z))$ on $D$. Evaluation is
injective because $\deg L(Z)=2d-e<\deg D$, and the poles of $z$
give root dimension $h^0(L)+1$. On $D$ all sections can be evaluated
in the fibers of $L$ or $L^2$. Take squared fiber coordinates for
$\cM$. The products span its evaluation by the displayed identity,
the surjectivity for $L^2$, and $z^2|_D=(zs)|_D$. The nonzero
word $z|_D$ vanishes at all $d+1$ points of $T$.

Over $\overline{\mathbb F}_q$ the curve, bundles, sections,
individual marks and fiber coordinates descend to a common finite
extension. Over $\mathbb C$, spread out the same data and bases of
the section spaces over a finitely generated integral
$\mathbb Z$-subalgebra. After localization the fibers are smooth
and geometrically integral, the marked sections are disjoint, and
the chosen bases commute with base change. The evaluation identities
persist. Invert nonzero minors witnessing injectivity and spanning,
and one nonzero coordinate of $z|_D$. At any closed point of the
resulting base the residue field is finite, the square is exact,
and the exceptional word still vanishes at the $d+1$ specified marks.
\end{proof}

\begin{proposition}[A boundary root on a given curve]\label{prop:hg-boundary}
Let $X/\mathbb F_q$ be a smooth projective geometrically integral
curve of genus $g\ge2$. Put $a=\lfloor(2d+g)/3\rfloor$ and assume
$\max\{a,2g+1\}\le e\le d-1$. After a finite extension there are
a degree-$2d$ target and $4d-2e$ distinct rational marks on $X$
whose complete evaluation code has an exact nongeometric root of
dimension $e+2-g$ in suitable fiber coordinates.
\end{proposition}
\begin{proof}
Over $\overline{\mathbb F}_q$ take any line bundle $L$ of degree
$e$. It is very ample, has $e+1-g$ sections, and its products span
$H^0(L^2)$ by Lemma~\ref{lem:normalgen}. We have
$3e\ge2d+g-2$ and $2e\ge d+g$, the latter since
$2(2d+g-2)\ge3(d+g)$ for $d\ge2g+2\ge g+4$.
These are precisely the two dimension inequalities in
Lemma~\ref{lem:small-boundary-criterion}.
\end{proof}

For $d\ge\lceil(5g+3)/2\rceil$ we may take $e=a$, giving
$T(g,d)=4d-2a+1$ by Corollary~\ref{thm:highgenus-closed}.
For $d\ge3g+1$, taking $e=d-1$ gives the sharp endpoint
$T(g,d;k_0)=2d+3$ by Section~\ref{sec:bounds}. Together with
\eqref{eq:proper-linear} for $r<k_0$, this yields
$T(g,d;r)=4d-2\max\{a,r+g-2\}+1$ throughout this range.

\subsection{The smallest admissible degree in every genus}\label{sec:min-scroll}

At $d=2g+1$, a complete series has dimension $k_0=g+2$.
We show that the upper bound $2d+4$ from Section~\ref{sec:bounds}
is sharp. The target curve and the auxiliary curve supporting the
root will be two nonisomorphic curves on the same rational normal
scroll.

\begin{theorem}\label{thm:min-scroll}
For every $g\ge2$, put $d=2g+1$. There are data over a finite field at
length $4g+5$ with an exact nongeometric root of dimension $g+2$.
Consequently $T(g,2g+1;g+2)=4g+6$.
\end{theorem}
\begin{proof}
\emph{The auxiliary curve and the scroll.}
Work over the algebraic closure $\bar k$ of a finite field of odd
characteristic. Choose a smooth hyperelliptic curve $Y$ of genus $g$, write
$\pi:Y\to\PP^1$ for its double cover, and let $A=\pi^*\cO_{\PP^1}(1)$.
Take a nontrivial $\eta\in\Pic^0(Y)[2]$. Set $m=\lfloor g/2\rfloor$,
$l=\lceil g/2\rceil$. For a general line bundle $L$ of degree $2g+1$,
both $L$ and $L'=L\otimes\eta$ satisfy
\[
 \pi_*L\simeq\cO_{\PP^1}(m)\oplus\cO_{\PP^1}(l),
 \qquad \pi_*L'\simeq\cO_{\PP^1}(m)\oplus\cO_{\PP^1}(l).
\]
Indeed, $\pi_*L$ has rank two and degree $g$ by Riemann--Roch and the
finiteness of $\pi$. The degree of $L\otimes A^{-(l+1)}$ is $g-1$ or
$g-2$, and a general bundle of either degree has no sections. The
projection formula and the splitting theorem for vector bundles on
$\PP^1$ then bound the larger summand degree by $l$, which determines
both degrees. The same dense open condition may be imposed after
translation by $\eta$.

Let $S=\PP(\pi_*L)$ parametrize one-dimensional quotients,
write $f$ for the class of a ruling fiber and $H$ for the tautological
divisor. The evaluation $\pi^*\pi_*L\to L$ is surjective and gives
$Y\to S$. The embedding defined by $H$ identifies $S$ with the smooth
rational normal scroll of type $(m,l)$ in $\PP^{g+1}$ and induces
the complete very ample series $|L|$ on $Y$. In particular,
$H|_Y=L$ and $\cO_S(f)|_Y=A$.
The intersection numbers are $H^2=g$, $Hf=1$, $f^2=0$, and
$K_S=-2H+(g-2)f$. Since $Yf=2$ and $YH=2g+1$, one has
$Y\sim2H+f$. Here and below $\sim$ denotes linear equivalence
of divisors on the surface.

\emph{The target curve.}
Choose a general member $X\in|3H+(1-g)f|$. This system is very ample.
In fact $H-(m-1)f$ embeds the scroll of type $(1,l-m+1)$, and
$2H+(m-g)f$ is globally generated, since each summand of its direct
image has degree at least $3m-g\ge0$. Their sum is the claimed
divisor. Bertini's theorem gives a smooth integral $X$ meeting $Y$
transversely. Adjunction gives genus $g$, and $XH=2g+1$, $Xf=3$.
For $g\ge3$, $X$ cannot be hyperelliptic. Maps of degrees two and three
to $\PP^1$ would define a birational map to a curve of bidegree
$(2,3)$ on $\PP^1\times\PP^1$, since the generic degree divides
both two and three. Such a curve has arithmetic genus two.
For $g=2$, both curves are hyperelliptic, so a separate argument
is needed. The scroll is a smooth quadric, and the system containing
$X$ has bidegree $(2,3)$ or $(3,2)$ and dimension eleven.
Its members isomorphic to $Y$ form a family of dimension at most
eight: the degree-two pencil is canonical, the degree-three pencil
varies in the two-dimensional $\Pic^3(Y)$ and has two sections,
and the choices of coordinates on the two copies of $\PP^1$
contribute at most six dimensions. Thus we may choose $X$ not
isomorphic to $Y$ in every genus $g\ge2$.
Their transverse intersection $D=X\cap Y$ consists of $4g+5$
distinct points.

\emph{The prescribed square.}
Set $\cM=\cO_S(2H)|_X$. The $3g+3$ sections of $\cO_S(2H)$ restrict
isomorphically to both $H^0(X,\cM)$ and $H^0(Y,L^2)$. Indeed,
$2H-Y\sim-f$ and $2H-X\sim-H+(g-1)f$ have no sections, and the
target dimensions follow from Riemann--Roch. The dimension of the
surface section space follows from the three summands of
$\Sym^2(\pi_*L)$, of degrees $2m,g,2l$. The two restriction maps agree on the common marked divisor $D$.
Choose an isomorphism $(L')^2\simeq L^2$ and compatible fiber
coordinates at those marks. Lemma~\ref{lem:normalgen} then gives
\[
 C=\ev_D H^0(Y,L'),\qquad
 \sq C= B=\ev_D H^0(X,\cM).
\]
Evaluation on $D$ is injective, so $\dim C=g+2$. Here $X$ is the
target curve and $Y$ is the auxiliary curve supporting this root.

\emph{Excluding a geometric root on the target curve.}
Let $Y'$ denote the image of $Y$ under $|L'|$. The columns of $C$
are the corresponding $4g+5$ marked points of $Y'$ on
$S'=\PP(\pi_*L')$. Write $H',f'$ for the classes on $S'$, so
$Y'\sim2H'+f'$ and $H'|_{Y'}=L'$.
The ideal of $S'$ is generated by the two-rowed minors of its scroll
matrix \cite[Proposition~(2.14)]{ArbarelloHarrisScroll}.

Suppose that $C$ were geometric on $X$, allowing monomial
equivalence. Its dimension forces the corresponding degree-$(2g+1)$
series on $X$ to be complete. A change of generator basis induces one
projectivity of the ambient space. Coordinate scalings preserve the
projective columns and a permutation only reorders them. The image $X'$
of the embedded curve under this projectivity therefore contains all
the marked columns on $Y'$. Each defining quadric of $S'$ vanishes on
$X'$: its restriction has degree $4g+2$ and vanishes at $4g+5$
distinct points. Hence $X'\subset S'$.
Write its class as $aH'+(2g+1-ag)f'$, using its degree.
Adjunction, $2g-2=X'(X'+K_{S'})$, gives $g(a-2)(a-3)=0$.
If $a=2$, the curves $X'$ and $Y'$ are distinct because
$X\not\simeq Y$, and their intersection number $4g+4$ is too
small. If $a=3$, their intersection number is $4g+5$, so $X'$
cuts out exactly the marked divisor $D$ on $Y'$.
Identifying $Y'$ with the abstract curve $Y$, this would give
\[
 \cO_Y(D)\simeq (L')^3\otimes A^{1-g}.
\]
The original intersection on $S$ instead gives
$\cO_Y(D)\simeq L^3\otimes A^{1-g}$.
The two classes differ by the nontrivial line bundle
$\eta^3=\eta$, a contradiction.
All the curves, bundles, sections, individual marked points and
fiber coordinates descend to a common finite extension of the
initial finite field.

The upper bound proved in Section~\ref{sec:bounds} gives the
matching threshold $4g+6$.
\end{proof}

\subsection{The exceptional small genera}

\begin{proposition}\label{prop:hg-small}
For every $1\le r\le k_0$, the respective values of $T(g,d;r)$ for
$(g,d)=(2,5),(2,6),(3,7)$ are $14,15,18$.
\end{proposition}
\begin{proof}
In all three cases $\binom{k_0}{2}<b$, since respectively $6<9$,
$10<11$ and $10<12$. These are exactly the pairs in genus $g\ge2$
with this property. Indeed $b=2k_0+g-1$, and
$b-\binom{k_0}{2}$ decreases with $k_0\ge g+2$, starting at
$(g+1)(4-g)/2$. For $g=2,3$ it is positive precisely at the
three listed pairs. In each case a root of dimension less than $k_0$
cannot span the target by its products. Thus every threshold equals
the complete-dimension endpoint. For $(2,5)$ and $(3,7)$ this is
Theorem~\ref{thm:min-scroll}. For $(2,6)$ the independent
complete-dimension argument in Section~\ref{sec:complete-dim-end}
gives the upper bound $2d+3=15$, and Proposition~\ref{prop:hg-boundary}
with $e=5$ gives a root of dimension five at length $14$.
\end{proof}

\begin{proposition}\label{prop:next-g4-nine}
The unrestricted threshold at $(g,d)=(4,9)$ is $T(4,9)=23$.
\end{proposition}
\begin{proof}
Corollary~\ref{thm:highgenus-closed} gives the upper bound $23$.
We construct an exact nongeometric root at length $22$.
Work over the algebraic closure $\bar k$ of a finite field of odd
characteristic, and choose a smooth nonhyperelliptic curve $X$ of
genus four. A general degree-seven line bundle $L$ has $h^0(L)=4$
and is very ample. Indeed, failure to separate a subscheme of
length two would put $L$ in the locus of classes
$\omega_X(A-P)$, with $A$ effective of degree two and $P\in X$.
This locus has dimension at most three in $\Pic^7(X)$.

The septic image of $X$ in $\PP^3$ lies on no quadric. On a smooth quadric a degree-seven curve of genus four has type $(2,5)$ up to exchanging the rulings, giving a degree-two pencil. On a quadric cone the strict transform on the Hirzebruch surface $\mathbb F_2$ has class $jC_0+7f$, where $C_0^2=-2$ and $f$ is a ruling. It meets $C_0$ nonnegatively, so $1\le j\le3$. The strict transform maps isomorphically to the smooth curve $X$, by finiteness and birationality. Adjunction gives genus $(j-1)(6-j)$, which forces $j=2$ and again yields a degree-two pencil. A reducible or double quadric cannot contain the nondegenerate integral image. It follows that the image $I$ of $\Sym^2H^0(L)$ in $H^0(L^2)$ has dimension ten and codimension one.

Fix a point $V$ and take a general effective divisor $E$ of degree four. We may require that $E$ is reduced, avoids $V$, and
\[
       h^0(\cO_X(E))=1,\qquad H^0(L^2(-E))\not\subseteq I .
\]
For the second condition consider the incidence pairs $(E,[u])$ with $u$ vanishing on $E$. This is a projective bundle over the fourth symmetric power of $X$ since $\deg L^2(-E)=10>2g-2$. Its projection onto $|L^2|$ is surjective, since a zero divisor of degree fourteen has a subdivisor of degree four. The pairs with $u\notin I$ thus form a dense open subset, and a general fiber over $E$ meets this subset. The Abel map from the fourth symmetric power to $\Pic^4(X)$ is dominant and generically one-to-one by Riemann--Roch. Consequently $L(V-E)$ is also a general degree-four class and its unique effective representative $Z$ is reduced and avoids $V$. Since $L(-Z)\simeq\cO_X(E-V)$ has no section, restriction identifies $H^0(L)$ with its four-dimensional space of values on $Z$.

Choose a nonzero $s_0\in H^0(L(V-Z))\simeq H^0(\cO_X(E))$. Multiplication by $s_0$ identifies $H^0(L(Z-V))$ with $H^0(L^2(-E))$ inside $H^0(L^2)$. Hence a general section of $L(Z-V)$ gives a meromorphic section $z$ of $L$ with $zs_0\notin I$. As $L(Z-V)$ has degree ten, we may take $z$ to have simple poles at $Z$ and simple zeros along $V+T$, where $T$ is reduced of degree ten and avoids $Z+V$. Put $\cM=L^2(Z)$. Principal parts at $Z$ identify $zH^0(L)$ with the quotient $H^0(\cM)/H^0(L^2)$. The intersection of $I+zH^0(L)$ with $H^0(L^2)$ is therefore $I$. For a general $s\in H^0(L(V))$ we now have
\[
               H^0(\cM)=I+zH^0(L)+\bar k\,zs,
\]
since the choice $s=s_0$ supplies a section outside the first two summands.

Take $D$ to be the zero divisor of $z(z-s)$ in $L^2(2Z)$.
The marking argument in Lemma~\ref{lem:small-boundary-criterion}
applies: $L(V)$ is generated since it has degree eight, and
$H^0(L)$ separates jets away from $V$. For general $s$ the divisor
$D$ therefore consists of $22$ distinct points, contains $T$, and
avoids $Z+V$. Evaluation on $H^0(L)+\bar k z$ is injective since
$\deg L(Z)=11$. The displayed equality and $z^2|_D=(zs)|_D$ give
the prescribed exact square in compatible coordinates, and the ten
zeros of $z|_D$ certify nongeometricity. All data descend to a
common finite extension.
\end{proof}

\subsection{Normally generated series at smaller degrees}\label{sec:next-degrees}
Below degree $2g+1$ we can still apply Lemma~\ref{lem:small-boundary-criterion}
by choosing both the curve and the line bundle.

\begin{corollary}\label{cor:nearby-degrees}
Let $g\ge3$, $d\ge2g+1$, $2d\ge5g-2$, and $a=\lfloor(2d+g)/3\rfloor$.
If $g\ge5$, or if $g\in\{3,4\}$ and $a\ge2g$, then $T(g,d)=4d-2a+1$.
In particular, $T(3,8)=21$, $T(4,10)=25$, and $T(4,11)=29$.
\end{corollary}
\begin{proof}
Corollary~\ref{thm:highgenus-closed} gives the upper bound, and
Proposition~\ref{prop:hg-boundary} supplies the matching example if
$a\ge2g+1$. It remains to treat $a=2g-1$ and $a=2g$, where the
genus assumptions give $a\ge g+3$. Take a general complex curve
$X$ and a general degree-$a$ line bundle $L$. This bundle is
nonspecial, and failure to separate a length-two subscheme $E$ would
make $\omega_XL^{-1}(E)$ effective of degree $2g-a$. Such classes
of $L$ vary in dimension at most $2+2g-a<g$ (the locus is empty
if $2g-a<0$). Thus $L$ is very ample.

The general curve has Clifford index $c=\lfloor(g-1)/2\rfloor$
\cite{GriffithsHarrisBN}, and $a\ge2g+1-c$ in all the cases at hand.
The Green--Lazarsfeld theorem \cite[Theorem~1]{GreenLazarsfeld}
therefore gives $\Sym^2H^0(L)\twoheadrightarrow H^0(L^2)$.
As above, $3a\ge2d+g-2$ and $2a\ge d+g$ since $d\ge g+4$.
With $h^0(L)=a+1-g$, Lemma~\ref{lem:small-boundary-criterion}
gives a root of dimension $a+2-g$ at length $4d-2a$ over a finite field.
\end{proof}

\section{The sharp threshold in the low-degree range}\label{sec:low-uniform}
Throughout this section $2g+1\le d$ and $2d\le5g-3$, so $g\ge5$. We first exclude lifts of rank at least three and bound the determinant degree in rank two. The residual linear series excludes the smallest possible determinant in certain residue classes, improving the preliminary length bound by two. Trigonal and tetragonal constructions then attain the resulting bound.
\subsection{The determinant of a rank-two lift}

\begin{lemma}\label{lem:small-range-higher-ranks}
Let $2g+1\le d$, $2d\le5g-3$, and $h=\lfloor(6d+g)/8\rfloor$. At lengths $n\ge4d-2h+1$, the lifted bundle has rank at most two.
\end{lemma}
\begin{proof}
Put $c=(2d-g+4)/8$. Since $n\ge(10d-g)/4+1$, the determinant bound gives $e\le E_t=d-(t-1)c$. We apply \eqref{eq:rank-monotonicity} to $t\ge4$. Indeed $c>1$, $E_4=(2d+3g-12)/8\le g-15/8$, and $10+E_4-6c\le(34-11g)/8<0$. The rank-four bound $\Phi(4)=10+5E_4/2$ is already too small, since
\[
 b-\Phi(4)=(22d-31g-84)/16\ge(13g-62)/16>0.
\]
At rank three, $e\le E_3=(2d+g-4)/4\le2g-2$. Lemma~\ref{lem:sections} and Clifford's inequality give $b\le6+2e+\max(0,e-g)$. If $e\le g$, this contradicts $b\ge3g+3$. If $e>g$, then $b-(6+3E_3-g)=(2d-3g-8)/4\ge(g-6)/4>0$ for $g\ge7$. The remaining pairs $(g,d)=(5,11),(6,13)$ have $n\ge29,33$, respectively, and hence $e\le3d-n\le g$.
\end{proof}

\begin{proposition}[The determinant map in rank two]\label{prop:rank-two-castel}
Suppose $g\ge2$, $d\ge2g+1$, and a lifted bundle $F$ of rank two
has determinant $L$ of degree $e\le2g-2$. Then $e\ge g+1$ and
$|L|$ defines a birational morphism onto its image. Moreover,
\[
             3h^0(L)\le2e+4-g,\qquad 8e\ge6d+g-7.
\]
\end{proposition}
\begin{proof}
Work over an algebraic closure and put $b=2d+1-g\ge3g+3$.
If $e\le g$, Clifford's inequality and Riemann--Roch give
$h^0(L)\le1+e/2$ and $h^0(L^2)\le1+e$. Lemma~\ref{lem:sections}
would give $b\le3+3e/2$, so $e\ge g+1$.

The generating quotient $W\otimes\cO_X\to F$ defines a map to the Grassmannian of rank-two quotients of $W$. Its Pl\"ucker line bundle pulls back to $L$ and has positive degree, so the image is a curve. Let $f:X\to Y$ be the induced finite map to the normalization of this image, and let $G$ be the universal quotient restricted to $Y$. If $\ell=\deg f$, then $F=f^*G$ and $\deg G=e/\ell$. The generators descend to $G$, so their products span a space of dimension at most $h^0(Y,\Sym^2G)$. Since the lifted pairing maps this space onto $H^0(\cM)$,
\[
 b\le h^0(Y,\Sym^2G)\le 1+h^0(\det G)+h^0((\det G)^2)
                      \le 3+3e/\ell .
\]
The second inequality is Lemma~\ref{lem:sections}; the last uses $h^0(A)\le\deg A+1$ for a line bundle of nonnegative degree. If $\ell\ge2$, the upper bound is at most $3g<b$. Thus $\ell=1$, where $\ell$ includes any inseparable degree. The Pl\"ucker sections consequently define a base-point-free birational subsystem of $|L|$, and the complete system has the same properties.

Set $s=h^0(L)$. Since $g>0$, birationality gives $s\ge3$.
Write $e-1=m(s-2)+\epsilon$ with $0\le\epsilon<s-2$.
Clifford's inequality and Riemann--Roch give $s\le1+e/2$, hence
$m\ge2$. If $m\ge3$ then $3s\le e+5\le2e+4-g$.
If $m=2$, apply Castelnuovo's genus bound to the degree-$e$
image in $\PP^{s-1}$, in its form valid in arbitrary characteristic
\cite[\S2.3, (2.5)]{AbdonTorres}. It gives
$g\le\binom m2(s-2)+m\epsilon=2e+4-3s$.
Since $e\ge g+1$, Riemann--Roch gives $h^0(L^2)=2e+1-g$. Lemma~\ref{lem:sections} now yields $2d+1-g=b\le1+s+2e+1-g$. Combining this with $3s\le2e+4-g$ gives $8e\ge6d+g-7$.
\end{proof}

\begin{lemma}[The last two possible lengths]\label{lem:two-shorter}
Write $p=5g-3-2d=8\nu+v\ge19$ with $v\in\{3,6,7\}$, put $U=\lfloor3p/8\rfloor$ and $e_*=2g-2-U$. If $n\ge4d-2e_*-1$, every lift of rank greater than one has rank two and degree $e_*$.
\end{lemma}
\begin{proof}
Here $g\ge p+5\ge24$ and $e_*=\lfloor(6d+g)/8\rfloor$. Hence $n\ge(10d-g)/4-1$ and $e\le E_t=d-(t-1)c$ for $c=(2d-g-4)/8>1$. Now $E_4=(2d+3g+12)/8\le g-10/8$, since $2d\le5g-22$. We have $10+E_4-6c\le(106-11g)/8<0$ and
\[
 b-(10+5E_4/2)=(22d-31g-204)/16\ge(13g-182)/16>0.
\]
Thus \eqref{eq:rank-monotonicity} again excludes every $t\ge4$. At rank three $e\le(2d+g+4)/4\le2g-2$, so the same section bound as in Lemma~\ref{lem:small-range-higher-ranks} applies. If $e\le g$, it gives $b\le6+2g<3g+3\le b$. For $e>g$, the exact determinant inequality gives $e\le E=2e_*+1-d=(3g-3+p)/2-2U$. Thus
\[
 b-(6+3E-g)=\frac{g-7-5p+12U}{2}
 \ge2\nu-1-2v+6\lfloor3v/8\rfloor .
\]
At $v=3,6,7$ the last expression is respectively $2\nu-1,2\nu-1,2\nu-3$, all positive because $\nu\ge2$. This excludes rank three. At rank two the determinant bound gives $e\le e_*$, and Proposition~\ref{prop:rank-two-castel} gives the reverse inequality.
\end{proof}

\subsection{The residual linear series}
The residual line bundle of $L$ is $\omega_X\otimes L^{-1}$. When $L$ has the smallest degree allowed by Proposition~\ref{prop:rank-two-castel}, Riemann--Roch makes this residual series large relative to its degree. Its map must factor through a cover of degree two or three. Finite duality then constrains the products of sections of $L$.

\begin{proposition}[The residual series of a rank-two lift]\label{prop:residual-exclusion}
Write $p=5g-3-2d=8\nu+v$, with $0\le v<8$. Set $u=\lfloor3v/8\rfloor$, $j=3\nu+u$ and $e_*=2g-2-j$. A rank-two lift cannot have determinant of degree $e_*$ in any of the following ranges.
\[
 \begin{array}{c|ccc}
 v&3&6&7\\ \hline
 \text{range of }\nu&\nu\ge2&\nu\ge3&\nu\ge7
 \end{array}
\]
For $v=7$ and $3\le\nu\le6$, the same exclusion holds under the additional hypothesis $h^0(\det F)=g-2\nu-2$.
\end{proposition}
\begin{proof}
Work over an algebraic closure and suppose $L=\det F$ has degree $e_*$. Put $h=h^0(L)$ and $H=g-2\nu-u$, and let $q(L)$ be the dimension of the image of $\Sym^2H^0(L)\to H^0(L^2)$. The filtration for a nowhere-vanishing section $\cO_X\hookrightarrow F$ in Lemma~\ref{lem:sections} gives
\[
                 b\le1+h+q(L).
\]
Indeed, the products from $F$ map into the product space of $L$, while the kernel of $\Sym^2F\to L^2$ has a filtration with quotients $\cO_X$ and $L$. Proposition~\ref{prop:rank-two-castel} gives birationality of $|L|$ and $h\le H$. Write $m=2(d-e_*)$, so that
\[
 h^0(L^2)=3H+u-3,\qquad b=h^0(L^2)+m,\qquad
 H+1-m=v-3u .
\]
Since $q(L)\le h^0(L^2)$, we have $h\ge m-1$. Thus $h=H$ for $v=3,6$, while $h\in\{H-1,H\}$ for $v=7$. In the additional range $3\le\nu\le6$ with $v=7$ the hypothesis is precisely $h=H$, since $u=2$.

Remove the fixed divisor $Z$ of $\omega_XL^{-1}$ and factor the map of the moving series through the normalization $Y$ of its image. We obtain a finite map $f:X\to Y$ of degree $k$ and a globally generated line bundle $A$ on $Y$ such that $\omega_XL^{-1}=f^*A(Z)$. If $r$ is the projective dimension of the moving series, Riemann--Roch gives $r=\nu$ when $h=H$ and $r=\nu-1$ when $h=H-1$. The hyperplane sections on $Y$ pull back to the complete moving series on $X$, so $h^0(A)=r+1$. Therefore
\[
                  r\le\deg A\le(3\nu+u)/k.
\]

To exclude $k=1$, apply Castelnuovo's bound to the birational moving series, of degree $D$ and projective dimension $r$:
\[
        g\le\pi(D,r)=\sum_{i\ge1}\max\{0,D-1-i(r-1)\},
        \qquad D\le3\nu+2.
\]
For $r=\nu$ and $\nu=2,3,4$, the values of $\pi(3\nu+2,\nu)$ are $21,20,22$, respectively. For $\nu\ge5$ the sum is $3\nu+9$. Each bound is less than $g\ge8\nu+v+5$. The case $r=\nu-1$ occurs here only for $\nu\ge7$, when $\pi(3\nu+2,\nu-1)=3\nu+15+\max\{0,9-\nu\}<8\nu+12\le g$.

Thus $k\ge2$. Also $k\le3$: when $r=\nu$, use $u<\nu$; when $r=\nu-1$, use $\nu\ge7$ and $3\nu+2<4(\nu-1)$. Suppose $k=2$. For $r=\nu$ we have $\deg A\le(3\nu+u)/2<2\nu$.
For $r=\nu-1$ we have $\nu\ge7$, so $\deg A\le(3\nu+2)/2<2(\nu-1)$.
Thus $\deg A<2r$ in both cases, and Clifford's inequality gives $H^0(Y,\omega_Y A^{-1})=0$. Since $X$ and $Y$ are smooth curves, their dualizing complexes are
$\omega_X[1]$ and $\omega_Y[1]$. The sheaf $f_*\cO_X$ is locally free
because it is torsion-free on the smooth curve $Y$. Thus finite duality
\cite[Tag 0AX4]{StacksDuality}, after cancelling the shifts, identifies $f_*\omega_X$ with $\mathcal H\!om_Y(f_*\cO_X,\omega_Y)$. Restriction along $\cO_Y\hookrightarrow f_*\cO_X$ thus gives a surjection $f_*\omega_X\to\omega_Y$, whose kernel has rank $k-1$. Locally this map evaluates a homomorphism at the unit. The unit has nonzero residue and extends to a local basis of the finite locally free algebra, so evaluation at the unit is surjective for inseparable maps as well. After tensoring by $A^{-1}$, the vanishing just proved places all sections of $L=\omega_X f^*A^{-1}(-Z)$ in the twisted kernel. For $k=2$ this kernel has rank one over $k(Y)$, so their ratios lie in $k(Y)$, contradicting birationality of $|L|$.

It remains to consider $k=3$. Since $\deg A\le \nu$ and $\deg A<2r$, Clifford's inequality and Riemann--Roch give $g(Y)=\deg A-r$. Thus $g(Y)=0$ for $h=H$ and $g(Y)\le1$ for $h=H-1$. The same duality argument places the sections of $L$ in a subspace of generic rank at most two over $k(Y)$. Let $G\subset f_*L$ be the subsheaf generated by $H^0(X,L)$. It is torsion-free and hence locally free on the smooth curve $Y$. Its rank is two, since rank one would again contradict birationality. All sections of $f_*L$ factor through $G$ by construction, so $H^0(Y,G)=H^0(X,L)$. Multiplication induces $\Sym^2G\to f_*(L^2)$, so the product map for $L$ factors through $H^0(Y,\Sym^2G)$ and $q(L)\le h^0(Y,\Sym^2G)$.

If $Y=\mathbb P^1$, both summands of $G$ have nonnegative degree, giving $q(L)\le h^0(\Sym^2G)=3h-3$. For $h=H$, this loses at least $u$ dimensions from $h^0(L^2)$, although $b\le1+h+q(L)$ permits a loss of at most $v-3u<u$. For $h=H-1$ the same inequality requires $q(L)=h^0(L^2)=3h+2$, again impossible. If $g(Y)=1$, then $h=H-1$. Write $a=\deg G$. We have $a>0$, since a generated degree-zero bundle is trivial and $h>2$. Riemann--Roch gives $a\le h$, and Lemma~\ref{lem:sections} yields
\[
       q(L)\le h^0(\Sym^2G)\le1+h^0(\det G)+h^0((\det G)^2)
                          =1+3a\le1+3h .
\]
This too is smaller than $3h+2$.
\end{proof}

\subsection{Trigonal curves and quadratic products}
We now construct the boundary examples. A balanced rational normal scroll contains trigonal curves whose canonical series and its projections have explicit quadratic products. The ruling restricts to their degree-three map to $\PP^1$.

\begin{proposition}[Boundary examples on trigonal curves]\label{prop:trigonal-boundary}
Let $g\ge4$, $a=\lfloor(g-2)/2\rfloor$, $0\le t\le a-1$, and $d\ge2g+1$. If
\[
        2d\le5g-3-8t,\qquad d\le3g-4-6t,
\]
then $T(g,d)\ge4d-4g+5+6t$. At the preceding length there exists an exact nongeometric root of dimension $g-2t+1$ over a finite field.
\end{proposition}
\begin{proof}
Work first over $\mathbb C$. Put $b=g-2-a$ and let $S=\mathbb P_{\mathbb P^1}(\cO(a)\oplus\cO(b))$ be the projective bundle of one-dimensional quotients, with tautological divisor $H$ and ruling class $f$. Thus $H^2=a+b=g-2$, $Hf=1$, $f^2=0$, and $K_S=-2H+(g-4)f$. Choose a general member $X$ of $|3H-(g-4)f|$. For Bertini's theorem, observe that $H-af$ is globally generated and $H-(a-1)f$ embeds the rational scroll of type $(1,b-a+1)$. The class of $X$ is the sum of this very ample divisor and the globally generated divisor $2(H-af)+(3a-g+3)f$, since $3a-g+3\ge0$ for $g\ge4$. By adjunction $K_X=H|_X$ has degree $2g-2$, and the ruling cuts out a pencil $A=f|_X$ of degree three.

Set $B=H-tf$ and $L=B|_X$. The hypothesis $a-t\ge1$ makes $B$ the very ample scroll embedding of type $(a-t,b-t)$. The restriction $H^0(S,B)\to H^0(X,L)$ is an isomorphism. Indeed $B-X=K_S-tf$ has no sections by restriction to a ruling, and $H^1(S,K_S-tf)$ is dual to $H^1(S,tf)=H^1(\mathbb P^1,\cO(t))=0$. It follows that
\[
          L=K_X(-tA),\qquad e=\deg L=2g-2-3t,\qquad h^0(L)=g-2t.
\]
The analogous restriction map for $2B$ is also an isomorphism: $2B-X=-H+(g-4-2t)f$ restricts to $\cO(-1)$ on every ruling, so its direct image and its first higher direct image on $\mathbb P^1$ both vanish. Multiplication of sections of $B$ spans $H^0(S,2B)$: in the split bundle description this is multiplication of binary forms in the three degrees $2(a-t)$, $a+b-2t$, and $2(b-t)$. Consequently the sections of $L$ span $H^0(X,L^2)$ by multiplication.

The hypotheses give $8t\le5g-3-2d\le g-5$, so $e\ge g$. They are exactly $2(d-e)\le h^0(L)+1$ and $2(d-e)\le d-g$, respectively. Lemma~\ref{lem:small-boundary-criterion} gives the stated finite-field root.
\end{proof}

\begin{proposition}[Projection from a point of a trigonal curve]\label{prop:trigonal-one}
Let $g\ge4$, $t\ge0$, and $d\ge2g+1$. If
\[
          2d\le5g-7-8t,\qquad d\le3g-7-6t,
\]
then $T(g,d)\ge4d-4g+7+6t$. At length $4d-4g+6+6t$ there is an exact nongeometric root of dimension $g-2t$ over a finite field.
\end{proposition}
\begin{proof}
Use the complex scroll $S$, curve $X$, and divisor $B=H-tf$ of Proposition~\ref{prop:trigonal-boundary}. The inequalities imply $g\ge9+8t$, so $a-t\ge2$. Choose a point $R$ of $X$ on a ruling that cuts $X$ transversely in three distinct points $R,P,Q$. Set
\[
       L=\cO_X(B)(-R),\quad e=2g-3-3t,\quad h=h^0(L)=g-2t-1.
\]
The dimension follows because $B|_X$ is globally generated. We first show that the products of sections of $L$ span a hyperplane in $H^0(L^2)$.

Project the scroll embedded by $B$ from $R$. Blowing up $R$ resolves the projection, and the strict transform of its ruling contracts to a point on a new smooth scroll $S'$. Indeed, writing $E=\cO(a-t)\oplus\cO(b-t)$, the linear forms through $R$ are the sections of the kernel $E'$ of the corresponding one-dimensional quotient $E\to k_{\pi(R)}$. Locally at the ruling, $E'$ is generated by one basis vector of $E$ and the other multiplied by a local parameter of the base. The induced map $\mathbb P(E)\dashrightarrow\mathbb P(E')$ is resolved by the stated blowup and contraction. The two summands in the splitting of $E'$ have degrees at least $a-t-1\ge1$: the inclusion $E(-\pi(R))\subset E'$ is generically an isomorphism, so any line summand quotient of $E'$ receives a nonzero map from $E(-\pi(R))$. Thus $S'=\mathbb P(E')$ is embedded by its tautological divisor $H'$. The transformed curve $X'$ has an ordinary node at the image of the ruling, with preimages $P,Q$, and is smooth elsewhere. Indeed, on the blowup its strict transform meets the contracted ruling transversely at precisely those two distinct points. Write $\nu:X\to X'$ for the normalization. Then $\nu^*H'=L$, since projection removes the base point $R$ from $B|_X$. The restriction isomorphism for $B$ in Proposition~\ref{prop:trigonal-boundary} shows that all sections of $L$ come from $H'$. The normalization is immersive on each branch at the node, so these sections separate first-order jets at every point of $X$.

Let $U$ be the span of their products in $H^0(L^2)$. Restriction identifies $H^0(S',2H')$ with $H^0(X',2H')$, because $2H'-X'$ has degree $-1$ on every ruling. Binary-form multiplication shows that these sections are spanned by products of sections of $H'$. A line bundle on the nodal curve identifies its two branch fibers. In compatible coordinates the normalization sequence therefore gives
\[
              U=\{w\in H^0(L^2):w(P)=w(Q)\}.
\]
This condition is independent because $2e\ge2g+1$ makes $L^2$ very ample.

Write $m=2(d-e)$, $v=d-e-1$. Choose a reduced divisor $V$ of degree $v$ away from $P,Q,R$. Both $L$ and $L(V)$ are globally generated, the latter because $\deg L(V)=d-1\ge2g$. Choose $m$ general distinct points forming $Z$ off $V+P+Q+R$. Evaluation at $Q+Z$ has maximal rank on both spaces: $Q$ imposes one condition, and successive general points impose independent conditions on each remaining nonzero kernel. The numerical hypotheses say
\[
          m+1\le h+1,\qquad m+1\le d-g=h^0(L(V)).
\]
A general section of $L(Z-V-P)$, of degree $d\ge2g+1$, gives a meromorphic section $z$ of $L$ with simple poles at $Z$ and simple zeros at $V+T$, where $T$ is reduced of degree $d+1$, contains $P$, and avoids $Q,Z,V$. Indeed, the moving zero divisor is a general member of the very ample system $|L(Z-V-P)|$ and avoids the prescribed finite set, including $P$.

Put $\cM=L^2(Z)$. On $H^0(\cM)$ consider the $m$ principal parts at $Z$ together with the difference of the values at $P,Q$ in the preceding coordinates. Their common kernel is $U$. The principal parts are arbitrary since $H^1(L^2)=0$, and the difference is nonzero already on $H^0(L^2)$, so this realizes $H^0(\cM)/U$ as a space of dimension $m+1$. For $w$ in $H^0(L)$ or $H^0(L(V))$, the section $zw$ is regular away from $Z$. After rescaling the quotient coordinates, its image is the evaluation of $w$ on $Z+Q$: the simple poles of $z$ give the $Z$ coordinates, and $z(P)=0$, $z(Q)\ne0$ give the last coordinate. Hence $zH^0(L)$ has cokernel of dimension at most one in this quotient, and $zH^0(L(V))$ surjects onto it. For general $s\in H^0(L(V))$ this proves
\[
                 H^0(\cM)=U+zH^0(L)+\mathbb C\,zs .
\]

As in Lemma~\ref{lem:small-boundary-criterion}, take the divisor $D$ of $z(z-s)$ in $L^2(2Z)$. At $V$ choose $s$ with nonzero leading term and at $T$ with nonzero value. Away from $V$, sections of $L$ inside $H^0(L(V))$ separate first-order jets, including at the individual branches $P,Q$. The double-zero incidence argument therefore makes $D$ reduced for general $s$ satisfying the spanning condition. Its degree is $4d-2e$ and it contains $T$. Evaluating $H^0(L)+\mathbb C z$ on $D$ gives an injective evaluation of dimension $h+1$. Its square equals $\ev_D H^0(\cM)$ by the spanning equality and $z^2|_D=(zs)|_D$. The $d+1$ zeros of the word given by $z$ exclude a geometric root. The reduction argument in Lemma~\ref{lem:small-boundary-criterion} gives the asserted finite-field data.
\end{proof}

\subsection{Tetragonal curves and simultaneous projection}
\begin{proposition}[Projected canonical and tetragonal series]\label{prop:tetragonal-boundary}
Put $p=5g-3-2d$ and $B_0=4d-4g+5$. For nonnegative integers $s,\ell$ satisfying $p\ge11s+3\ell$, one has
\[
             T(g,d)\ge B_0+2(4s+\ell).
\]
At the preceding length there is an exact nongeometric root of dimension $g-3s-\ell+1$ over a finite field.
\end{proposition}
\begin{proof}
For $s=0$ we use the canonical series of a general complex curve $X$. Since $3\ell\le p\le g-5$, we have $\ell+1\le c=\lfloor(g-1)/2\rfloor$, the Clifford index of $X$ by Brill--Noether theory \cite{GriffithsHarrisBN}. Every effective divisor of degree at most $\ell+2$ has exactly one section. Otherwise Riemann--Roch would give at least two sections of its Serre dual as well, and its Clifford index would be at most $\ell<c$. For an effective divisor $R$ of degree $\ell$, take $L=\omega_X(-R)$. Then $h^1(L)=1$ and $h^0(L)=g-\ell$. For every length-two subscheme $Z$, the equality $h^0(\cO_X(R+Z))=h^0(\cO_X(R))=1$ shows by Riemann--Roch that $Z$ imposes two conditions on $H^0(L)$. Thus $L$ is very ample. Its degree $e=2g-2-\ell$ satisfies $e\ge2g+1-2h^1(L)-c$, so the Green--Lazarsfeld theorem \cite[Theorem~1]{GreenLazarsfeld} gives normal generation. Finally $p\ge3\ell$ and $g-5+p\ge2p\ge4\ell$ give $2(d-e)\le h^0(L)+1$ and $2(d-e)\le d-g$. Lemma~\ref{lem:small-boundary-criterion}, including specialization to a finite field, gives the stated root.

Suppose $s\ge1$. Now $g-5\ge p\ge11s+3\ell$ gives $g\ge16$. Work over $\mathbb C$. Let $S=\mathbb P_{\mathbb P^1}(E)$ parametrize one-dimensional quotients of a sum of three line bundles of degrees differing by at most one and totaling $g-3$. Write $a=\lfloor(g-3)/3\rfloor$ for the least summand degree, $H$ for the tautological divisor and $f$ for the class of a ruling plane. Let $c_1,c_2$ differ by at most one and sum to $g-5$. Take a general complete intersection $X=Q_1\cap Q_2$ with $Q_i\sim2H-c_i f$. Both systems are very ample: $2a-\max c_i\ge(g-8)/6\ge1$, and $2H-c_if$ is the sum of the very ample $H-(a-1)f$ and the globally generated $H-af+(2a-c_i-1)f$. Successive applications of Bertini give a smooth integral curve. Adjunction and $K_S=-3H+(g-5)f$ give $K_X=H|_X$, of degree $4(g-3)-2(g-5)=2g-2$. The ruling cuts out a pencil $A=f|_X$ of degree four.

Put $B=H-sf$ and $M=B|_X=K_X(-sA)$. Choose $\ell$ distinct points of $X$ over distinct base points of $\mathbb P^1$ and denote their sum by $R$. We will prove that $L=M(-R)$ is very ample and that $\Sym^2H^0(L)\to H^0(L^2)$ is surjective. The inequalities $g-5\ge11s+3\ell$ give $a-s\ge\ell$ and $c_i-2s\ge\ell-1$.

Restriction identifies $H^0(S,B)$ with $H^0(X,M)$. In the Koszul resolution of $\mathcal I_{X/S}(B)$, the two middle summands $\cO_S(B-Q_i)$ restrict to $\cO(-1)$ on each ruling plane and have zero cohomology. The left term is $\cO_S(K_S-sf)$, whose $H^1$ and $H^2$ vanish by Serre duality and the vanishing of $H^2(S,\cO_S(sf))$ and $H^1(S,\cO_S(sf))$. For the resolution twisted by $2B$ the left term restricts to $\cO(-2)$ on each ruling plane, again with zero cohomology. The middle terms $\cO_S((c_i-2s)f)$ have vanishing $H^1$. Thus $H^0(S,2B)\to H^0(X,M^2)$ is surjective.

Let $\pi:S\to\mathbb P^1$ be the ruling. The points of $R$ specify one-dimensional quotients of $E(-s)$; let $E'$ be the kernel of the resulting evaluation $E(-s)\to\bigoplus_{P\in R} k_{\pi(P)}$. Then $H^0(E')=H^0(L)$. Every summand of $E'$ has degree at least $a-s-\ell\ge0$: the inclusion $E(-s)(-\pi(R))\subset E'$ is generically an isomorphism, so each summand quotient of $E'$ receives a nonzero map from the former bundle. The degree of $E'$ is $g-3-3s-\ell$. Splitting on $\mathbb P^1$ therefore gives $h^0(L)=g-3s-\ell$. Multiplication of binary forms in each pair of summands also shows that products of $H^0(E')$ span $H^0(\Sym^2 E')$.

Inside $H^0(S,2B)$, the space $H^0(\Sym^2E')$ consists exactly of the sections vanishing twice on $S$ at every point of $R$. Indeed, take a base parameter $x$ at $\pi(P)$ and a local basis $u,v,w$ of $E(-s)$ with $P=[0:0:1]$. The kernel $E'$ is generated by $u,v,xw$. Thus the coefficients of $uw,vw$ in a quadratic section must be divisible by $x$, and the coefficient of $w^2$ by $x^2$. In the chart $w\ne0$ these are precisely the conditions that the section belong to the square of the ideal $(u/w,v/w,x)$ of $P$.

Given a section of $M^2$ vanishing twice on $X$ at the points of $R$, lift it to a section $q$ of $2B$ by the restriction just proved. At each $P\in R$, we have $q(P)=0$ and its differential annihilates the tangent to $X$. The differentials of the local equations of $Q_1,Q_2$ span this conormal space, since $X$ is their smooth complete intersection. Since $c_i-2s\ge\ell-1$, a section of $\cO_{\mathbb P^1}(c_i-2s)$ can have independently prescribed values at the $\ell$ distinct base points. We can therefore subtract multiples of the equations of $Q_1,Q_2$ to kill both transverse derivatives at all chosen points, without changing $q|_X$. The corrected section vanishes twice on $S$ at every point of $R$, so it lies in $H^0(\Sym^2E')$ and is a sum of products of sections of $L$. This proves surjectivity onto $H^0(L^2)$.

The degree $e=\deg L=2g-2-4s-\ell$ is at least $g+1$, so $L^2$ is very ample. Since the products span $H^0(L^2)$, they have no common zero, so $L$ is globally generated. If the restriction of $H^0(L)$ to a subscheme of length two had rank at most one, the restricted products would span at most one dimension, contrary to the surjectivity just proved and the very ampleness of $L^2$. Thus $L$ is very ample.

Finally $2(d-e)\le h^0(L)+1$ is exactly $p\ge11s+3\ell$, and $2(d-e)\le d-g$ follows from $g-5+p\ge2p\ge16s+4\ell$. Lemma~\ref{lem:small-boundary-criterion} supplies the asserted finite-field root at length $4d-2e$.
\end{proof}

\subsection{Matching the bounds}\label{sec:matching}
\begin{proof}[Proof of Theorem~\ref{thm:global-summary} in higher genus]
For $2d\ge5g-2$, put $a=\lfloor(2d+g)/3\rfloor$. When $a\ge2g+1$, Proposition~\ref{prop:hg-boundary} attains the upper bound in Corollary~\ref{thm:highgenus-closed}. For $a\in\{2g-1,2g\}$, Corollary~\ref{cor:nearby-degrees} covers $g\ge5$ and the cases $g=3,4$ with $a=2g$. Proposition~\ref{prop:next-g4-nine} treats $(4,9)$, and Proposition~\ref{prop:hg-small} gives all three exceptional thresholds.

Now take $0\le p=5g-3-2d\le g-5$ and put $B_0=4d-4g+5$. The preceding constructions give exact nongeometric roots at length $B_0+2j-1$ with the dimensions in the table.
\begin{equation}\label{eq:boundary-parameters}
\begin{array}{l@{\quad}c@{\quad}c@{\quad}c}
\text{series} & j & \text{condition} & \dim C \\
\hline
\text{trigonal} & 3s+w & 8s+4w\le p & g+1-2s-w \\
\text{tetragonal or canonical} & 4s+\ell & 11s+3\ell\le p & g+1-3s-\ell
\end{array}
\end{equation}
Here $s\ge0$, $w\in\{0,1\}$ and $0\le\ell\le3$. In the first row apply Proposition~\ref{prop:trigonal-boundary} or~\ref{prop:trigonal-one} according as $w=0$ or $1$. The remaining degree condition $12s+6w\le g-5+p$ follows from $g-5+p\ge2p$. Also $g\ge8s+4w+5$ gives the required lower bound on the scroll summands. The second row is Proposition~\ref{prop:tetragonal-boundary}, with $s=0$ supplied by the canonical series.

Write $p=8\nu+v$, $0\le v<8$. The largest $j$ in the first row is
$J_3=3\nu+\lfloor v/4\rfloor=\lfloor p/4\rfloor+\lfloor p/8\rfloor$.
In the second row $11s+3\ell=\lceil11j/4\rceil$, so the largest $j$ is $J_4=\lfloor4p/11\rfloor$. This gives the lower bound $B_0+2\max\{J_3,J_4\}$.

\smallskip\noindent\emph{Exclusion above the constructed lengths.}
Put $U=\lfloor3p/8\rfloor$ and $e_*=2g-2-U=\lfloor(6d+g)/8\rfloor$. At $n\ge4d-2e_*+1$, Lemma~\ref{lem:small-range-higher-ranks} permits only ranks one and two. Rank two would imply $e\le e_*-1$ by the determinant inequality and $e\ge e_*$ by Proposition~\ref{prop:rank-two-castel}. Hence every root is geometric at these lengths, giving the preliminary upper bound $B_0+2U$.

To compare this preliminary bound with the constructions, write
\[
 U=3\nu+\lfloor3v/8\rfloor,\qquad
 J_4=3\nu+\lfloor(4v-\nu)/11\rfloor.
\]
Both $J_3$ and $J_4$ are at most $U$, and $U-J_3$ is zero or one. It is one precisely at $v=3,6,7$. At those residues the equality $J_4=U$ holds, respectively, for $\nu\le1$, $\nu\le2$ and $\nu\le6$. In all cases with $\max\{J_3,J_4\}=U$ the preceding upper bound is sharp.

If $\max\{J_3,J_4\}<U$, the parameters are exactly those in the displayed ranges of Proposition~\ref{prop:residual-exclusion}, with $p\ge19$. By Lemma~\ref{lem:two-shorter}, at length $n\ge4d-2e_*-1$ any lift of rank greater than one would have rank two and determinant degree $e_*$. Proposition~\ref{prop:residual-exclusion} rules it out. The resulting upper bound is $B_0+2(U-1)=B_0+2\max\{J_3,J_4\}$. This proves \eqref{eq:all-low}.
\end{proof}

\begin{example}
At $(g,d)=(24,49)$, $p=19$ gives $J_3=J_4=6$ and $U=7$. Both constructions attain length $116$. The residual series excludes lengths $117$ and $118$. A rank-two lift would have $h^0(L)=19$ and $q(L)\le3\cdot19-3=54$, giving at most $1+19+54=74$ independent products for a target of dimension $75$. Thus $T(24,49)=117$. At $(28,57)$, $p=23$ gives $J_3=7$ and $J_4=8$. Subtracting twice the tetragonal pencil from the canonical series realizes length $136$, two beyond the trigonal construction, and $T(28,57)=137$.
\end{example}

\section{Thresholds with a minimum root dimension}\label{sec:dimension-all}
\subsection{The proper dimensions}
The minimum dimension can restrict the two boundary families in different ways.
We first treat the range where both occur.

\begin{proof}[Proof of Theorem~\ref{thm:proper-all}\textup{(ii)}: formula \eqref{eq:proper-low}]
Set $p=5g-3-2d\ge0$ and assume $r\le g+1$. Write $x=g+1-r$.
Put $B_0=4d-4g+5$, $J_3=\lfloor p/4\rfloor+\lfloor p/8\rfloor$, $J_4=\lfloor4p/11\rfloor$, $D_x=\lfloor3x/2\rfloor$, and let $J$ denote the outer maximum in \eqref{eq:proper-low}.

\smallskip\noindent\emph{Boundary examples.}
The families in \eqref{eq:boundary-parameters} have length $B_0+2j-1$.
For the trigonal family write $j=3s+w$ with $w=0,1$. The restrictions
on $p$ and on the root dimension are $8s+4w\le p$ and $2s+w\le x$.
The largest allowed $j$ is $\min\{J_3,D_x\}$, since both caps are
congruent to zero or one modulo three. For the tetragonal family write
$j=4s+\ell$ with $0\le\ell\le3$. The restrictions are
$\lceil11j/4\rceil=11s+3\ell\le p$ and
$\lceil3j/4\rceil=3s+\ell\le x$, so the largest $j$ is
$\min\{J_4,\lfloor4x/3\rfloor\}$. Choosing the larger of these two
values gives an exact nongeometric root of dimension at least $r$ at
length $B_0+2J-1$.

\smallskip\noindent\emph{Exclusion above the constructed lengths.}
If $J=\max(J_3,J_4)$, the unrestricted upper bound in Theorem~\ref{thm:global-summary} applies. Suppose $J<\max(J_3,J_4)$. Either $J=D_x$, or
\begin{equation}\label{eq:proper-exceptional-case}
 p=8\nu+7,\quad 3\le \nu\le6,\quad x=2\nu+2,\quad J=3\nu+1 .
 \tag{$\ast$}
\end{equation}
Indeed, $D_x\le J_3$ gives $J=D_x$. If $D_x>J_3$, a strict drop requires
$J_4>J_3$. With $p=8\nu+v$ and $0\le v<8$, we have
$J_3=3\nu+\lfloor v/4\rfloor$ and
$J_4=3\nu+\lfloor(4v-\nu)/11\rfloor$.
Thus $J_4>J_3$ only for $v=3,\ 0\le\nu\le1$,
$v=6,\ 0\le\nu\le2$, or $v=7,\ 0\le\nu\le6$.
In each case $J_4=J_3+1$, so the strict drop is equivalent to
$\lceil2J_4/3\rceil\le x<\lceil3J_4/4\rceil$.
For $v=3$ the possible values of $J_4$ are $1,4$ and for $v=6$
they are $2,5,8$, all giving empty intervals. For $v=7$ one has
$J_4=3\nu+2$ and the interval contains just $2\nu+2$ if
$3\le\nu\le6$, and no integer otherwise. In both branches $J\ge x$.

Let $n\ge B_0+2J$ and write $a=d-2g-1\ge0$. If the lift has rank $k\ge3$, its degree $e$ satisfies $e\le d-(a+J+7/2)(k-1)$ by \eqref{eq:det-bound}. In particular $e\le2g-6-a-2J<2g-2$. Lemma~\ref{lem:sections} and Clifford's bound give
\[
 \dim C\le k+e/2\le k+d/2-(a+J+7/2)(k-1)/2
             \le g-a/2-J<r.
\]
The penultimate inequality evaluates the decreasing affine function at $k=3$. Thus a lift of rank greater than one must have rank two. Its determinant $L$ satisfies $e\le2g-3-J$, while $h^0(L)\ge r-1=g-x$. By Proposition~\ref{prop:rank-two-castel},
\[
                 2g-2-e\le\lfloor3x/2\rfloor=D_x.
\]
This contradicts $2g-2-e\ge J+1$ when $J=D_x$.

In \eqref{eq:proper-exceptional-case} the rank-two bound
$e\ge\lfloor(6d+g)/8\rfloor$ forces $e=2g-2-(3\nu+2)$.
The same Castelnuovo inequality and $h^0(L)\ge g-x$ force
$h^0(L)=g-2\nu-2$. This is the maximal-section case of
Proposition~\ref{prop:residual-exclusion} for $v=7$ and
$3\le\nu\le6$, which excludes this determinant. Thus only rank
one remains.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:proper-all}\textup{(ii)}: formula \eqref{eq:proper-linear}]
Proposition~\ref{prop:hg-small} treats $(g,d)=(2,5),(2,6),(3,7)$
in every dimension. Its values agree with \eqref{eq:proper-linear}
for $r<k_0$. Exclude these three pairs below.

\emph{Dimensions $r\ge g+2$.}
Put $a=\lfloor(2d+g)/3\rfloor$ and $E=\max\{a,r+g-2\}$.
Then $2g\le E\le d-1$. For $E\ge2g+1$,
Proposition~\ref{prop:hg-boundary} gives an exact nongeometric root
of dimension $E+2-g\ge r$ at length $4d-2E$. If $E=2g$, then
$g\ge3$ since in genus two $d\ge7$ and $a\ge5$.
A general degree-$2g$ line bundle on a general complex curve is very ample
and normally generated as in Corollary~\ref{cor:nearby-degrees}.
The two inequalities in Lemma~\ref{lem:small-boundary-criterion}
follow from $3E\ge2d+g-2$ and $2E\ge d+g$.
For the second, $a\le E=2g$ implies $2d\le5g+2$ and hence $d\le3g$.
The lemma now supplies the same root dimension and length.

For $E=a$, one has $a\ge2g$, so $2d\ge5g$ and the unrestricted upper bound of Theorem~\ref{thm:global-summary} applies. For $E=r+g-2$ put $h=k_0-r\ge1$. At $n\ge4d-2E+1=2d+2h+3$, the determinant estimate for a lifted bundle of rank $t\ge2$ gives $e\le d-(h+3/2)(t-1)$. For $e\ge2g-1$, Riemann--Roch and Lemma~\ref{lem:sections} give $r_C\le t+e-g\le k_0-(h+1/2)(t-1)<r$. For $e\le2g-2$, Clifford's bound, including the degree-zero case, gives
\[
 r_C\le t+e/2\le d/2+h/2+3/4+(1/4-h/2)t
    \le (r+g)/2+3/4 < r .
\]
Here $h\ge1$, and the last strict inequality uses $r\ge g+2$. This excludes every rank $t\ge2$.

Thus $T(g,d;r)=4d-2E+1$ for $g+2\le r<k_0$.
If $p<0$, Theorem~\ref{thm:global-summary} gives
$T(g,d)=4d-2a+1$, yielding \eqref{eq:proper-linear}.
If $p\ge0$, one has $a\le2g-1$ and $T(g,d)\ge4d-4g+5$,
so the same minimum applies.

\smallskip\noindent\emph{The plateau for $p<0$.}
It remains to take $r\le g+1$. Here $a\ge2g-1$, so
$r+g-2\le a$ and \eqref{eq:proper-linear} reduces to $T(g,d;r)=T(g,d)$.
For $a\ge2g+1$ use Proposition~\ref{prop:hg-boundary} with $e=a$.
For $a=2g-1$ or $2g$, the construction in
Corollary~\ref{cor:nearby-degrees} gives the same root of
dimension $a+2-g\ge g+1$ whenever its genus hypotheses hold.
The only remaining pair is $(4,9)$, where
Proposition~\ref{prop:next-g4-nine} gives dimension five.
In every case the example attains length $T(g,d)-1$.

\end{proof}

For $(g,d)=(36,73)$ we have $p=31$, $J_3=10$, and $J_4=11$.
At $r=28$ the tetragonal family gives a root at length $174$ and
$T=175$. Raising $r$ to $29$ gives $x=8$, so the tetragonal cap
falls to $\lfloor 4x/3\rfloor=10$ while the trigonal cap remains at
least $J_3$. The sharp threshold falls to $173$.

\subsection{The complete-dimension endpoint}\label{sec:complete-dim-end}
We complete the proof of Theorem~\ref{thm:complete-short}. Its elliptic cases follow from Theorem~\ref{thm:dimension}\textup{(i)}. In higher genus, Section~\ref{sec:bounds} proves rigidity from length $2d+4$ onward, and from length $2d+3$ when $d\ge3g+1$. Theorem~\ref{thm:min-scroll} supplies sharpness at $d=2g+1$. Thus it remains to prove rigidity at
\[
                    g\ge2,\qquad 2g+2\le d\le3g,\qquad n=2d+3.
\]
For these degrees, Proposition~\ref{prop:hg-boundary} with $e=d-1$ already gives a nongeometric root of dimension $k_0$ at length $2d+2$.

We exclude a higher-rank lift at the remaining length by studying the inverse of its pairing. The line bundle
\[
                        N=\cO_X(D)\otimes\cM^{-1}
\]
has degree three. If $N$ is globally generated, the determinant series
factors through the trigonal pencil (Lemma~\ref{lem:trigonal-scroll}).
Lemma~\ref{lem:full-trigonal-pairs} then compares the inverse forms at
two points in a common fiber. If $N$ has a base point,
Lemma~\ref{lem:inverse-basepoint} bounds the number of trivial summands
of $F$. We use this bound to reduce to a double cover of $\mathbb P^1$,
which Proposition~\ref{prop:full-double-exclusion} excludes.

Work over the algebraic closure until higher ranks have been excluded. Suppose the lift has rank $t\ge2$, degree $e$ and generating space of dimension $r_C\ge k_0$. The section estimate in Section~\ref{sec:bounds} excludes $e\ge2g-1$. Set $a=3g-d\ge0$ and write
\[
 q=r_C-k_0,\qquad \ell=r_C-t,\qquad s=e-2\ell,\qquad
 R=\operatorname{div}(\det\beta)-(t-1)D,\qquad \rho=\deg R .
\]
The integers $q,\ell,s,\rho$ are nonnegative: the dimension assumption gives $q\ge0$, the generators give $r_C\ge t$, and \eqref{eq:h0F} together with Clifford's inequality gives
$\ell+1\le h^0(\det F)\le1+e/2$.
The determinant estimate gives $R\ge0$. Substituting the definitions yields the two identities
\begin{equation}\label{eq:full-budget}
 t=2g-a+1+q-\ell,\qquad
 \rho=2d-3(t-1)-2e=a-\ell-2s-3q .
\end{equation}
In particular $g\ge a+2$ by $d\ge2g+2$. Throughout the next three
lemmas we retain these hypotheses, in particular $r_C\ge k_0$,
$e\le2g-2$ and $q,\ell,s,\rho\ge0$.

\paragraph{The inverse form.}
Let $s_D$ be the divisor section of $\cO_X(D)$. The meromorphic symmetric map
\[
                    \alpha=s_D\beta^{-1}:F^*\dashrightarrow F\otimes N
\]
has total pole length $\rho$. To check this, use Smith normal form over the local discrete valuation ring at each point: an invertible meromorphic matrix becomes diagonal with powers of a uniformizer as its entries. Off $D$, the exponents for $\alpha$ are $-b_1,\ldots,-b_t$, with $b_i\ge0$ and $\sum b_i=\operatorname{ord}_P R$. On $D$, the exponents are $1,-b_2,\ldots,-b_t$ with the same sum for the $b_i$, since $\beta$ has rank one modulo the uniformizer. Thus
\[
             J=s_R\alpha:F^*\longrightarrow F\otimes N(R)
\]
is regular, where $s_R$ denotes the divisor section of $\cO_X(R)$. Its determinant has divisor $D+(t-1)R$. At a point $P$ of $R$, at most one elementary divisor of $J$ is a unit, since at most one $b_i$ equals $\operatorname{ord}_P R>0$. Away from $R$, the fiber rank of $J$ is at least $t-1$. Projectively, $\adj(J)$ recovers $\beta$ in the dual frames.

\begin{lemma}[Determinant series on a trigonal curve]\label{lem:trigonal-scroll}
Assume $d\ge2g+2$ and the numerical conditions \eqref{eq:full-budget} of a hypothetical lift of rank $t\ge2$ at $n=2d+3$. If $\pi:X\to\mathbb P^1$ has degree three, the morphism defined by $L=\det F$ factors through $\pi$.
\end{lemma}
\begin{proof}
Split $\pi_*L$ into line bundles on $\mathbb P^1$, and let $E$ be the sum of the summands of nonnegative degree. The complete space $H^0(L)$ generates $L$, so $\pi^*E\to L$ is surjective. If $E$ has rank one, this is an isomorphism of line bundles and all sections come from the base. Rank three would imply $H^1(L)=0$ and $h^0(L)=e+1-g$. This is impossible since $h^0(L)\ge\ell+1$ and
$e-\ell=a-s-3q-\rho\le a\le g-2$.

In rank two write $b=\deg E=h^0(L)-2\ge\ell-1$. The quotient $\pi^*E\to L$ maps $X$ into the ruled surface $S=\mathbb P(E)$ of one-dimensional quotients. The degree onto its image divides three. If this degree is three, the image projects birationally to $\mathbb P^1$ and the map factors through $\pi$ (a rational map from a smooth curve to the projective surface extends). Otherwise the image is a birational model of $X$ meeting a ruling fiber $f$ in degree three. With $H$ the tautological divisor, $H^2=b$, $Hf=1$ and $K_S=-2H+(b-2)f$. The image has class $3H+(e-3b)f$, since the pullback of $H$ is $L$. Adjunction bounds its geometric genus by its arithmetic genus, giving
\[
   g\le 2e-3b-2\le 2e-3\ell+1
       =\ell+2s+1=a+1-3q-\rho<g .
\]
This excludes the birational case.
\end{proof}

\begin{lemma}[Comparison on pairs in a trigonal fiber]\label{lem:full-trigonal-pairs}
Suppose $N=\pi^*\cO(1)$ for a degree-three map $\pi:X\to\mathbb P^1$,
and the generating quotient $W\otimes\cO_X\to F$ is pulled back from
a quotient $W\otimes\cO_{\mathbb P^1}\to G$. Write
$G=\bigoplus_{i=1}^t\cO(m_i)$ with
$m_1\ge m_2\ge\cdots\ge m_t\ge0$. Then a lift of rank $t\ge2$
at $n=2d+3$ must satisfy
\[
                        g\le1+3(m_1+m_2)+\rho .
\]
\end{lemma}

\begin{proof}
Suppose, for contradiction, that $g>1+3(m_1+m_2)+\rho$.
The cover is separable: in characteristic three a purely inseparable triple cover of $\mathbb P^1$ would give $k(X)^3=k(\mathbb P^1)$, forcing $X$ to be rational.
On $X\times X$ pull back the diagonal of $\mathbb P^1\times\mathbb P^1$
by $\pi\times\pi$. Subtract the diagonal $\Delta_X$, obtaining the effective
divisor $Y$ whose general points are ordered pairs of distinct points in a common
fiber. Separability gives multiplicity one on $\Delta_X$ and makes $Y$
generically reduced. This is the trace curve of the pencil \cite{vanderGeerKouvidakis}. The divisor $Y$ is Cartier on the smooth surface $X\times X$, so it has no embedded components. Its generic reducedness therefore implies that it is reduced. Both projections $p_i:Y\to X$ are
finite of degree two. The intersection $\Xi=\Delta_X|_Y$ is an effective
Cartier divisor on $Y$, including at the ramified fibers. Its length is
\[
              \deg\Xi=6-\Delta_X^2=2g+4 .
\]
Indeed the pullback of the diagonal on $\mathbb P^1\times\mathbb P^1$
has degree six on $\Delta_X$, and the normal bundle of $\Delta_X$
is the tangent bundle of $X$. Write $h=\pi p_1=\pi p_2$ on $Y$.

Let $\Gamma\subset F^*$ be the subsheaf of local inputs $u$ for which
$\alpha(u)$ is regular. It is a vector bundle. At $P$, its inclusion into
$F^*$ is given in suitable bases by powers of a uniformizer with
nonnegative exponents summing to $\operatorname{ord}_P R$.
Dualizing and taking exterior squares gives
\[
               \bigwedge^2\Gamma^*\ \subseteq (\bigwedge^2 F)(R),
\]
since the sum of any two exponents is at most their total.
The maps $u\mapsto(u,\alpha u)$ are now regular everywhere.
For inputs $u$ from $p_1^*\Gamma$ and $v$ from $p_2^*\Gamma$, form the pairing
\[
              B(u,v)=\langle\alpha u,v\rangle
                          -\langle u,\alpha v\rangle
                        \quad\text{in }h^*\cO(1).
\]
Both copies of $F$ identify with $h^*G$, so the two contractions have the
same target. On $\Xi$ the projections agree as morphisms, including on its
nonreduced structure. On $X$ the two contractions on
$\Gamma\otimes\Gamma$ are regular and agree at the generic point by
symmetry of $\alpha$. They therefore agree everywhere, and pulling this
identity back to $\Xi$ gives zero there even over poles of $\alpha$. Thus $B$ takes values in
$h^*\cO(1)(-\Xi)$. Taking its two-rowed minors and using the exterior-square
inclusion on each factor gives entries in line bundles of the form
\[
 h^*\cO(2+m_i+m_j+m_k+m_l)
       (p_1^*R+p_2^*R-2\Xi),\qquad i<j,\quad k<l .
\]
The inclusions used here remain injective on $Y$: the projections are flat,
since $Y$ is a reduced curve finite and dominant over the smooth curve $X$
on every component. The degree of each displayed bundle on $Y$ is at most
\[
   6(2+2m_1+2m_2)+4\rho-2(2g+4)
       =4(1+3(m_1+m_2)+\rho-g).
\]

Under the contrary assumption the displayed degree bound is negative, so all the two-rowed minors of $B$ vanish. For integral $Y$ this follows
by passing to its normalization. If $Y$ is reducible, the generic degree-three
separable fiber has cyclic monodromy: a transitive subgroup of $S_3$ fails to
act transitively on ordered pairs of distinct letters only for the cyclic
subgroup of order three. Then $Y$ has two components exchanged by switching
the factors. Each of the displayed line bundles is invariant under this switch
and has half its total degree on each component. The same vanishing follows
there as well.

Over the algebraic closure of $k(\mathbb P^1)$, identify the three fibers of
$F$ using $G$ and trivialize $\cO(1)$. The three matrices
$\alpha_1,\alpha_2,\alpha_3$ are symmetric and invertible; the vanishing
of the minors just proved makes every difference have rank at most one.
The three matrices therefore lie in an affine subspace of dimension at most one, whose direction has rank at most one. Indeed, the difference of two nonzero symmetric rank-one matrices
with distinct image lines has rank two, since their defining linear
functionals are independent. All cofactors vary affinely on such a line:
in a determinant with a rank-one increment, terms containing two increment
columns vanish. Hence the three adjugate matrices span at most two
dimensions. Recovering $\beta$ scales each adjugate by a nonzero scalar,
and evaluation on $W$ uses the same generating vectors on the three fibers.
The matrix of values of all products $\beta(w,w')$ on these fibers would
have rank at most two. Their span is $H^0(\cM)$, whose evaluation has rank
three: on each closed fiber the restriction is surjective because
$\deg(\cM\otimes N^{-1})=2d-3>2g-2$, and thus the evaluation to
$\pi_*\cM$ is surjective also at the generic point. This contradiction
proves the inequality.
\end{proof}

\begin{lemma}[The case of a base point]\label{lem:inverse-basepoint}
Write $F=\cO_X^{t-p}\oplus F_1$ with $H^0(F_1^*)=0$. Then $2p\le e$. If $N$ has a base point, then $t\le 2p+\rho+1$.
\end{lemma}
\begin{proof}
A nonzero map from a generated bundle to $\cO_X$ is split by a global section: some generator has nonzero constant image. Repeating gives the displayed splitting, and the remaining summand $F_1$ is generated. If $p>0$, then $p+1$ general sections generate $F_1$. At a fixed point a $p\times(p+1)$ matrix that is not surjective has codimension two, and varying the point adds only one dimension. The kernel of this generating map is $(\det F)^{-1}$. Dualizing its exact sequence and using $H^0(F_1^*)=0$ gives $p+1\le h^0(\det F)\le1+e/2$.

Among the constant sections of the trivial summand of $F^*$, those mapped regularly by $\alpha$ form a space $U$ of dimension at least $t-p-\rho$. Indeed, the map taking their images modulo the regular sections factors through a space of principal parts of length $\sum_{P,i} b_i=\rho$, by the local exponents above. At any point $P$, the kernel of the fiber evaluation map on $\alpha(U)$ has dimension at most one. In the local diagonal bases, an input whose image lies in the maximal ideal times the target must vanish modulo that ideal in every direction with exponent at most zero. The space of remaining directions has dimension at most one, and the constant inputs inject into the input fiber. If every section of $N$ vanishes at $P$, the regular images of $U$ take values in the $p$-dimensional summand $(F_1\otimes N)|_P$. This gives $t-p-\rho\le p+1$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:complete-short}]
Continue at $n=2d+3$ with $g\ge2$ and $2g+2\le d\le3g$, and put $\delta=d-2g=g-a\ge2$.

\emph{The generated case.}
Suppose first that $N$ is generated. Two general sections give a degree-three map $\pi:X\to\mathbb P^1$, with $N=\pi^*\cO(1)$. By Lemma~\ref{lem:trigonal-scroll}, the complete series of $\det F$ factors through $\pi$. The map to the Grassmannian of rank-$t$ quotients of $W$ is defined in its Pl\"ucker embedding by sections of $\det F$. Their ratios lie in $k(\mathbb P^1)$, so the Pl\"ucker embedding gives a rational classifying map over $k(\mathbb P^1)$. The valuative criterion of properness extends this map over the smooth base curve. Pulling back the universal quotient gives $F=\pi^*G$ together with its specified generators. For $G=\bigoplus\cO(m_i)$ generated and $m=\sum m_i$, we have $e=3m$ and $t+\ell\le h^0(G)=t+m$. Lemma~\ref{lem:full-trigonal-pairs} now gives
\[
                  g\le1+3m+\rho=1+a+3\ell-3m-3q\le a+1 ,
\]
contrary to $g\ge a+2$.

\smallskip\noindent\emph{The case where $N$ is not generated.}
There is a point at which every section of $N$ vanishes; this includes $h^0(N)=0$. Let $b_L=h^0(\det F)-1$ and let $p=t-h^0(F^*)$. By Lemma~\ref{lem:inverse-basepoint} and its proof,
\[
  b_L\ge\ell,\qquad b_L\ge p\ge(t-\rho-1)/2=\delta+s+2q\ge s+2 .
\]
Set $c=e-2b_L\ge0$ by Clifford's inequality or Riemann--Roch. Then $c\le s\le b_L-2$. If the determinant morphism were birational onto its nondegenerate image of degree $e=2b_L+c$ in $\mathbb P^{b_L}$, Castelnuovo's bound \cite[\S2.3, (2.5)]{AbdonTorres} would give
\[
   g\le \pi(2b_L+c,b_L)=b_L+2c+1=2e-3b_L+1
     \le\ell+2s+1=a-3q-\rho+1<g .
\]
The formula holds also at $c=b_L-2$, by the usual division of $e-1$ by $b_L-1$. Hence the map has degree at least two. The nondegenerate image has degree at least $b_L$, whereas $e\le3b_L-2$. The degree is exactly two. Let $\tau:X\to Y$ map to the normalization of that image. As in the generated case, the Pl\"ucker coordinates of the generating quotient descend to $Y$, and properness extends the resulting classifying map across every point of $Y$. Thus $F=\tau^*G$, with its generating quotient defined over $Y$. We have $m=\deg G=e/2$ and $t+\ell\le h^0(Y,G)$.

It remains to show that the base curve $Y$ is rational. On a smooth curve of positive genus a generated nonzero bundle $E$ with $H^0(E^*)=0$ satisfies $h^0(E)\le\deg E$. For rank one this follows from Riemann--Roch and Clifford's inequality. In higher rank $h^0(E)>\operatorname{rk}E$, since a generating surjection between bundles of equal rank would trivialize $E$. Choose a nonzero section vanishing at a point and saturate its image to a line subbundle of positive degree. The quotient is again generated and has no trivial quotient. Induction on the rank and the bound for the line subbundle prove the claim. Split $G=\cO_Y^{t-p'}\oplus E$ with $H^0(E^*)=0$, as in Lemma~\ref{lem:inverse-basepoint}. Each trivial summand pulls back, so $p\le p'$. If $Y$ had positive genus, then
\[
          t+\ell\le h^0(G)\le t-p'+m,
          \qquad p\le m-\ell=s/2 .
\]
This contradicts $p\ge\delta+s+2q$. Therefore $Y\simeq\mathbb P^1$. Proposition~\ref{prop:full-double-exclusion}, proved in Appendix~\ref{sec:double-appendix}, excludes this last case.

\smallskip\noindent\emph{Descent and sharpness.}
The bundle and its pairing were constructed over $k$. Their generic rank is unchanged by extension of constants, so the exclusion of $t\ge2$ over $\bar k$ forces rank one over $k$. Lemma~\ref{lem:bundle} recovers the square-root line bundle there, and $r_C\ge k_0$ forces the complete series. This proves the remaining upper bound in Theorem~\ref{thm:complete-short}. For $g\ge2$ and $d\ge2g+2$, Proposition~\ref{prop:hg-boundary} with $e=d-1$ gives sharpness at length $2d+2$. At $d=2g+1$, Theorem~\ref{thm:min-scroll} gives sharpness at length $2d+3$. In genus one, both endpoint values follow from Theorem~\ref{thm:dimension}\textup{(i)}, whose upper bounds and boundary examples were proved in Sections~\ref{sec:bounds} and~\ref{sec:boundary-family}, with Appendix~\ref{sec:cubic} treating $d=3$.
\end{proof}

\subsection{The rational curve}\label{sec:genus-zero}
Now allow $g=0$, $d\ge1$ and $1\le r\le d+1$ in the definition of the threshold. A genus-zero curve with a marked rational point is $\mathbb P^1$. Its complete evaluation codes are generalized Reed--Solomon codes.
\begin{proposition}\label{prop:zero-all}
For every $d\ge1$ and $1\le r\le d+1$,
\[
       T(0,d;r)=4d-2\max\{\lfloor 2d/3\rfloor,r-2\}+1 .
\]
\end{proposition}
\begin{proof}
The construction and determinant bound of Lemma~\ref{lem:bundle} apply on $\mathbb P^1$. A generated $F$ splits into line bundles of nonnegative degrees with sum $e$. Thus $r_C\le t+e$ and $2d+1\le h^0(\Sym^2 F)=(t+1)e+\binom{t+1}{2}$. Put $a=\lfloor2d/3\rfloor$. For $n\ge4d-2a+1$ the inequality $(t-1)(n-2d)\le2(d-e)$ excludes $t\ge4$, since $n-2d>2d/3$. At $t=3$ it gives $e\le 2a-d-1\le d/3-1$, whereas $2d+1\le4e+6$; these are inconsistent for $d\ge2$, and for $d=1$ the bound on $e$ is negative. At $t=2$ the section bound forces $e\ge\lceil(2d-2)/3\rceil=a$, contrary to the length bound. Independently, a lift of rank $t\ge2$ with $r_C\ge r$ satisfies
\[
        (t-1)(n-2d-2)\le2(d-r+1),
\]
by using $e\ge r-t$. Since $d-r+1\ge0$, this gives $n\le4d-2r+4$. Together the two exclusions prove the asserted upper bound.

For $d\ge2$ take $e=\max\{a,r-2\}$ and $L=\cO_{\mathbb P^1}(e)$.
Here $1\le e\le d-1$, so $L$ is very ample and multiplication of
binary forms spans $H^0(L^2)$. Since $3a\ge2d-2$ and $2a\ge d$,
we have $2(d-e)\le\min\{e+2,d\}$.
Lemma~\ref{lem:small-boundary-criterion} gives an exact nongeometric
root of dimension $e+2\ge r$ at length $4d-2e$.
This also covers $r=1,2$, for which $e=a$.

When $d=1$, take the quadruples $(\infty,0,1,2)$ and $(\infty,0,1,3)$ over $\mathbb F_{101}$. They are inequivalent even after reordering: the orbit of the cross ratio $2$ is $\{2,51,100\}$ and does not contain $3$. Under the quadratic Veronese map either quadruple becomes a projective frame of $\mathbb P^2$, since three distinct points of a smooth conic are noncollinear. The two frames are projectively equivalent, so the degree-one code from one quadruple has a Schur square monomially equivalent to the target from the other. Its dimension is two. A geometric realization on the latter marking would have to use the complete series of $\cO(1)$, contrary to the inequivalence of the two original quadruples. This proves sharpness at length four.
\end{proof}

\section{Further questions}
The thresholds above are uniform over finite fields. For a fixed
curve over a fixed field, the available rational points and the
classes in its Picard group restrict the boundary constructions.
Which marked curves admit a nongeometric root at length $T(g,d;r)-1$?
Even when the length is attained, it remains to classify the lifts
that occur there. For example, in the low-degree range, do all
extremal rank-two lifts with the same determinant degree arise from
the linear series used in Section~\ref{sec:low-uniform}?

A second question concerns higher Schur powers. For a prescribed
$m$th power, the lifted products give a symmetric multilinear form
whose values at the marks are pure tensors. For $m>2$, what bound
on the number of such marks can replace the determinant estimate
\eqref{eq:det-bound}?

\appendix
\section{Proof of the closed higher-genus bound}\label{sec:closed-proof}

\begin{proof}[Proof of Corollary~\ref{thm:highgenus-closed}]
Let $a=\lfloor(2d+g)/3\rfloor$ and
$h=d-a=\lceil(d-g)/3\rceil$. At $n\ge4d-2a+1$, a lift of rank
$t\ge2$ satisfies
\[
 e\le d-(t-1)(h+\tfrac12),\qquad b=2d+1-g\ge4g-1 .
\]

\emph{Ranks at least four.}
The integral degree bound at $t=4$ is $3a-2d-2\le g-2$.
Hence at $t\ge4$ we have $e\le E_t=g-2-(t-4)h$.
In \eqref{eq:rank-monotonicity} take $c=h$ and $E_4=g-2$.
For $g\ge5$, $6h\ge2(d-g)\ge3g-2\ge g+8$.
For $2\le g\le4$, $h\ge2$ in the stated range, again giving
$6h\ge g+8$. Thus $\Phi(t)\le\Phi(4)=(5g+10)/2$.
This is below $4g-1$ for $g\ge5$ and below $b$ in the smaller
genera except at $(3,7)$ and $(4,9)$. At those two pairs the exact
rank-four upper bound $3a-2d-2$ is $-1$ and $1$, respectively,
and drops by at least $h$ in every higher rank. In the latter case
a generated determinant of degree at most one must have degree zero,
which forces $b\le\binom52=10$ at $t=4$, whereas $b=15$.

\emph{Rank three.}
Here $e\le E_3=2a-d-1\le E=(d+2g-3)/3$. In the three ranges
$e\le g-1$, $g\le e\le2g-2$, and $e\ge2g-1$, respectively, the
section constraint $b\le3+2h_g(e)+h_g(2e)$ gives
\[
 b\le6+\max\{2e,\,3e-g,\,4e-3g\}.
\]
At $e=E$, subtracting the three candidate upper bounds from $b$
gives $(4d-7g-9)/3$, $d-2g-2$, and $(2d-2g-3)/3$, respectively.
All three are positive if $d\ge2g+3$.
For $d\le2g+2$, the hypotheses leave the pairs below.
Since $h_g$ is nondecreasing, its values at $E_3$ exclude each one.
\[
\begin{array}{c|rrrrrrr}
 (g,d)&(2,6)&(3,7)&(3,8)&(4,9)&(4,10)&(5,12)&(6,14)\\ \hline
 E_3&1&2&3&4&5&5&7\\
 3+2h_g(E_3)+h_g(2E_3)&7&10&11&14&16&15&20\\
 b&11&12&14&15&17&20&23
\end{array}
\]

\emph{Rank two.}
If $e\le2g-2$, monotonicity gives
$b\le1+h_g(e)+h_g(2e)\le1+g+(3g-3)=4g-2$.
If $e\ge2g-1$, Riemann--Roch instead gives
$b\le3e+3-2g$, so $e\ge\lceil(2d+g-2)/3\rceil=a$.
This contradicts $e\le d-h-\tfrac12=a-\tfrac12$.
Only rank one remains.
\end{proof}

\section{The degree-three exception at length nine}\label{sec:cubic}
We exhibit a nongeometric root at length nine over $k=\F_{101}$,
although the target line bundle has a rational square root. For nine
general points in $\PP^5$ over $\mathbb C$, Coble related the Veronese
surfaces through the points to square roots of the hyperplane bundle
on their elliptic normal sextic \cite[Theorem~19]{Coble}.

Put
\[
 A=\begin{pmatrix}x&2z&2y\\2z&y&2x\\2y&2x&z\end{pmatrix},
 \qquad Y=\det A=17xyz-4(x^3+y^3+z^3),
\]
and let $X$ be the plane cubic defined by
$f=Y+(x+86y+82z)(x+84y+99z)(x+17y+55z)=0$.
With $(x,y,z)^{\mathsf T}=M(u,v,w)^{\mathsf T}$, where
\[
 M=\begin{pmatrix}31&41&64\\62&31&6\\82&8&93\end{pmatrix},
 \qquad \det M=75,
\]
the polynomial $35f$ becomes $v^2w-u^3+10uw^2-28w^3$.
Its Weierstrass discriminant is $32$, so $X$ is smooth of genus one,
with $j(X)=83$.

The nine distinct points $P_i=(x_i:y_i:1)$ in the table satisfy $f=Y=0$.
Write $D=\sum_i P_i$, $H=\cO_X(1)$ and $B=\ev_D H^0(X,H^2)$ in affine
fiber coordinates. The six ternary quadratic monomials give a basis of
$B$ by restriction and injectivity of evaluation. Let $C$ have generator
columns $v_i=(1,u_i,w_i)^{\mathsf T}$.
\[
\begin{array}{c|rrrrrrrrr}
i&1&2&3&4&5&6&7&8&9\\\hline
x_i&11&26&40&36&43&100&37&52&81\\
y_i&87&88&62&2&44&83&54&65&93\\
u_i&56&6&21&82&14&6&54&43&4\\
w_i&8&17&14&51&21&48&37&44&75\\
a_i&7&10&25&70&21&79&32&56&8
\end{array}
\]

\begin{proposition}[A nongeometric elliptic root at length nine]\label{prop:cubic-nine-sharp}
The code $C$ is a three-dimensional nongeometric monomial root of $B$,
with $\diag(a_i)\sq C=B$.
\end{proposition}
\begin{proof}
The six upper-triangular entries of $S=\operatorname{adj}(A)$, in row
order, have coefficient determinant $84$ in the basis
$(x^2,xy,xz,y^2,yz,z^2)$. The table gives
$S(P_i)=a_i v_i v_i^{\mathsf T}$ and $\det(v_1,v_2,v_3)=15$.
Thus $\dim C=3$, and evaluation of the six entries gives
$\diag(a_i)\sq C=B$. This alignment lifts to $S|_X$, of generic
rank three since $\det S=Y^2$ and $Y$ is not proportional to $f$.

The projective columns of $C$ determine a unique plane cubic.
Indeed, $A(P_i)v_i=0$ by the adjugate identity, and
$A(P_i)v_i=A(v_i)P_i$ by the displayed formula for $A$. Hence
$Y(v_i)=0$. The evaluation matrix of
$1,u,w,u^2,uw,w^2,u^3,u^2w,uw^2$ on the nine pairs $(u_i,w_i)$
has determinant $9$, so the space of ternary cubics vanishing at all
nine columns is spanned by $Y$. Set
\[
 Z=12(x+y)+17z,\qquad U=51z+52Z,\qquad V=51(x-y).
\]
The coordinate change has determinant $6$ in the order $(U,V,Z)$, and $-Y=V^2Z-U^3-60UZ^2-50Z^3$. Thus $Y=0$ is
smooth with discriminant $65$ and $j$-invariant $79$. A geometric
realization of $C$, even over $\bar k$, would embed $X$ by a complete
degree-three series in $\PP^2$. A projective change of basis would
take the nine marked images to the columns of $C$, up to permutation.
The embedded cubic would then be $Y=0$, contrary to $j(X)=83$.

We also determine the ranks of the lifts for all alignments. A parity-check matrix
of $B$ is the following matrix of rank three, which annihilates the
six quadratic evaluation rows.
\[
 Q=\begin{pmatrix}
 0&0&0&7&91&20&25&61&99\\
 24&56&97&0&0&0&76&71&80\\
 28&45&78&94&77&82&0&0&0
 \end{pmatrix}.
\]
Its projective columns $q_i$ are distinct. The vanishing three-column
minors have index sets $123,456,789,247$, as is seen directly from $Q$.
In the coordinates $(z_0:z_1:z_2)$ of the columns of $Q$, the first
three triples lie on the coordinate lines. The fourth lies
on $z_0+z_1+z_2=0$ and is the only triple all of whose points occur in a
second triple. Thus any projectivity preserving the columns permutes
the coordinate lines and fixes their distinguished fourth line.
Its matrix is a coordinate permutation up to scalar, since fixing
$z_0+z_1+z_2=0$ forces all diagonal multipliers to agree.
For the two nonzero coordinates $h,j$ of a point, $h/j+j/h$ is
invariant under coordinate permutations. At $q_1,q_3,q_5,q_6,q_8,q_9$
its values are respectively $91,18,55,78,61,13$, so all six points
off the fourth line are fixed. Each coordinate line is therefore fixed
and the projectivity is the identity.

A monomial automorphism of $B$ acts by inverse transpose on $B^\perp$
and hence induces such a projectivity on the columns of $Q$. Since the
columns are distinct projectively and nonzero, the permutation is
trivial and all multipliers agree. Thus every alignment differs from
$\diag(a_i)$ by a scalar. Its lift is a scalar multiple of $S|_X$ and has generic rank three.
\end{proof}

Together with Theorem~\ref{thm:rigidity}, this gives $T(1,3;r)=10$
for $1\le r\le3$. Rescaling the target fiber coordinate at $P_i$ by
$a_i^{-1}$ makes $C$ an exact root.

\section{The inverse form on a double cover}\label{sec:double-appendix}
We complete the exclusion in Section~\ref{sec:complete-dim-end}, using its notation over an algebraically closed field. Here $r_C\ge k_0$, $e=\deg F\le2g-2$, and the nonnegative integers $q,\ell,s,\rho$ satisfy \eqref{eq:full-budget}. The bundle $N=\cO_X(D)\otimes\cM^{-1}$ has degree three, and $R$ is the effective residual determinant divisor of degree $\rho$. The local exponents of a meromorphic matrix at $P$ are the exponents of a uniformizer in its Smith normal form, listed in nondecreasing order. We use the same convention for rectangular matrices of full column rank.

\begin{proposition}\label{prop:full-double-exclusion}
Suppose $d\ge2g+2$ and $n=2d+3$. If $N$ is not globally generated, a lift of rank $t\ge2$ as in Section~\ref{sec:complete-dim-end} cannot have its generating quotient pulled back along a double cover $\pi:X\to\mathbb P^1$.
\end{proposition}
\begin{proof}
Let $A=\pi^*\cO(1)$, and split the generated bundle downstairs to write $F=\bigoplus_{i=1}^t A^{m_i}$, where $m_1\ge\cdots\ge m_t\ge0$. Put $m=\sum m_i=e/2$. From \eqref{eq:full-budget}, with $\delta=d-2g=g-a\ge2$, we obtain
\begin{equation}\label{eq:double-budget-final}
 m=a-\rho-\tfrac32s-3q\le g-2-\rho,\qquad
 t=2\delta+1+2s+4q+\rho\ge\rho+5 .
\end{equation}
Moreover $m>0$: otherwise $F$ is trivial and Lemma~\ref{lem:inverse-basepoint} gives $t\le\rho+1$. The cover is separable, since a purely inseparable double cover of a rational curve in characteristic two would make $X$ rational.

Let $H=N(R)$ and split $\pi_*H=\cO(u)\oplus\cO(v)$ with $u\ge v$. Riemann--Roch gives $u+v=2+\rho-g$. The first summand gives a nonzero section $\sigma$ of $H A^{-u}$ with zero divisor $S$ of degree $3+\rho-2u$. In pullback frames the $ij$-entry of $J=s_R\alpha$ is a section of $H A^{w}$ of weight $w=m_i+m_j$. By the projection formula it vanishes identically if $w<-u$. If $w<-v$, it is $\sigma$ times a section pulled back from $\mathbb P^1$.

We claim $u\ge1$. Otherwise put $l=-u\ge0$. In each nonzero term
of $\det J$, the $t$ weights are at least $l$ and sum to $2m$.
Thus $l\le2m/t<m$, since $m>0$ and $t\ge5$. We also have
$-v=g-2-\rho-l\ge m-l$. If three weights were at least $-v$,
the total would be at least $3(m-l)+(t-3)l\ge3m-l>2m$.
Hence at least $t-2$ factors vanish along $S$ in every term, giving
$(t-2)S\le D+(t-1)R$. On the support of $S$, the reduced divisor $D$
contributes at most $\deg S$. Consequently
\[
 (t-3)(\rho+3)\le(t-3)\deg S\le(t-1)\rho .
\]
This gives $3(t-3)\le2\rho$, contrary to $t\ge\rho+5$.

We now have $-v=g-2-\rho+u>m$. Except possibly for $(i,j)=(1,1)$, every weight satisfies $m_i+m_j\le m$: for $i=j\ge2$ use $2m_i\le m_1+m_i\le m$. Thus all of the last $t-1$ columns of $J$ are $\sigma$ times a matrix from the base. Let $G'=\bigoplus_{i=2}^t\cO(m_i)$ and $G=\bigoplus_{i=1}^t\cO(m_i)$. The restriction of the meromorphic inverse form has the expression
\[
 \alpha|_{\pi^*(G')^*}= f\,\pi^*U,
 \qquad U:(G')^*\longrightarrow G(u),\qquad f=\sigma/s_R.
\]
Here $f$ is a nonzero meromorphic section of $N A^{-u}$ with divisor $S-R$. The matrix $U$ has full column rank since $\alpha$ is generically invertible.

Consider the ordered local exponents of this $t\times(t-1)$ restriction at $P$. The sum of the absolute values of their negative exponents is at most $\operatorname{ord}_P R$: the polar parts of the restricted image form a submodule of the polar parts of the full image. At most one exponent is positive. Indeed, for the full map $\alpha$, the reductions of regular inputs whose images belong to the maximal ideal times the target form a subspace of dimension at most one, since the local Smith exponents of $s_D\beta^{-1}$ in
Section~\ref{sec:complete-dim-end} have exactly one positive entry at a
mark and none elsewhere. The domain of the restriction is a direct summand, so its reduction injects into the full input fiber. In Smith bases the dimension of this subspace for the restricted map is exactly the number of its positive exponents. Among the $t-1$ ordered exponents, at most
$\operatorname{ord}_P R\le\rho<t-2$ are negative and at most one is
positive. Thus the $(t-2)$nd exponent is both nonnegative and
nonpositive at every point.

For $y=\pi(P)$, write $b_y$ for the $(t-2)$nd local exponent of $U$ and $e_P$ for the ramification index. Pulling back a Smith form multiplies all exponents by $e_P$, and multiplying by $f$ shifts them by the same integer. With regular local frames in the indicated line bundles, the vanishing exponent gives
\[
                 \operatorname{ord}_P(f)=-e_P b_y\qquad(P\mid y).
\]
Only finitely many $b_y$ are nonzero. Thus $\operatorname{div}(f)$ is the pullback of the integral divisor $-\sum_y b_y y$ and has even degree, also in characteristic two. But $\deg\operatorname{div}(f)=\deg(N A^{-u})=3-2u$ is odd. This excludes the lift.
\end{proof}

\section*{Funding}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\section*{AI Use Declaration}
During the preparation and revision of this manuscript, generative AI tools were used for literature searches, comparisons with related work, mathematical reasoning and proof checking, finding examples, and drafting and editing the manuscript. The mathematical claims, proofs, and final presentation remain the responsibility of the author.

\section*{Data Availability}
The numerical data appear in Section~\ref{sec:example},
Section~\ref{sec:genus-zero} and Appendix~\ref{sec:cubic}.
The accompanying C++17 program \texttt{verify\_schur\_square\_roots.cpp}
checks the explicit examples over $\F_{101}$ using exact arithmetic.
No external datasets were used.

\end{document}